\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks,bookmarksnumbered,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={The optimal homogeneous Wielandt injectivity exponent D squared minus D plus one and its extremizers},
  pdfauthor={Yiheng Fang},
  pdfsubject={Injectivity of matrix product states and homogeneous word spans}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\row}{row}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ad}{Ad}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\allowdisplaybreaks[2]
\title{The optimal homogeneous Wielandt injectivity\\
exponent \(D^2-D+1\) and its extremizers}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(S\) be a linear space of complex \(D\times D\) matrices for which
the products of some fixed positive length span the full matrix algebra.
We prove that the greatest possible first such length is \(D^2-D+1\).
This determines the optimal injectivity index of a normal matrix product
state in terms of its bond dimension. For \(D\ge3\) the extremizers form
two similarity classes of pencils, one represented by a construction of
Yi Yu. We compute the dimensions of all their homogeneous powers.
For \(D\ge3\), with at least three independent generators the maximum
is \(D^2-D\), again with two classes. Each is obtained from a maximizing
pencil by adjoining a single matrix unit. Intersecting the resulting
space with a conjugate recovers a maximizing pencil. With at least four independent
generators the maximum is \(D^2-D-1\) for \(D\ge3\).
The proof uses growth of restrictions along a flag, trace duality
between commutators and centralizers, and two circular word counts
arising from opposite orders on a pencil.
\end{abstract}



\tableofcontents

\section{Introduction}\label{sec:intro}

A family of matrices may generate the full matrix algebra even though
its products of each fixed length span a proper subspace. For example,
the two off-diagonal matrix units in size two generate all four units,
but the parity of the length determines whether a product is diagonal
or off-diagonal. Once a single length gives the full algebra, every
subsequent length does as well. How late can this first full length be,
and what do the families that take longest have in common?

Write \(n=D\) for the matrix size, \(E=\mathbb C^n\) and \(M=\End(E)\).
For subspaces \(U,V\subseteq M\), let \(UV\) denote the linear span of
the products \(XY\) with \(X\in U\), \(Y\in V\). Given \(S\subseteq M\), put
\[
 V_0=\mathbb C I,\qquad V_j=S^j\quad(j\ge1),\qquad
 p=n-1,\qquad N=np,\qquad K=N+1.
\]
We call \(V_j\) the \emph{layer} of length \(j\). It uses words of
\emph{exactly} \(j\) letters from \(S\). A layer is \emph{full} if it equals
\(M\), and \emph{deficient} otherwise. We call \(S\) \emph{normal} if it
has a full layer of positive length, and define its \emph{injectivity index} by
\[
 i(S)=\min\{j\ge1:V_j=M\}.
\]
A \emph{pencil} is a two-dimensional space of letters. We regard two
spaces as equivalent when \(S'=GSG^{-1}\) for some \(G\in\mathrm{GL}(E)\).
In particular, changing the basis of letters preserves the space.
By multilinearity, even a redundant list of generators gives the same
layers. All restrictions on the number of independent letters below
refer to \(\dim S\).

For a tuple \(A_1,\ldots,A_d\) spanning \(S\), consider the length-\(j\)
boundary map of a matrix product state \cite{PGVWC,CGRP},
\[
  X\longmapsto
  \big(\tr(XA_{a_1}\cdots A_{a_j})\big)_{1\le a_1,\ldots,a_j\le d}.
\]
Its kernel is \(V_j^\perp\) for the bilinear pairing \(\tr(XY)\).
Testing on matrix units shows that this pairing is nondegenerate, so
the kernel has dimension \(n^2-\dim V_j\). Conversely, any basis of a
normal space gives such a tuple. Thus the maximum of \(i(S)\) answers
Question~3 of Cirac, Garre-Rubio and P\'erez-Garc\'ia
\cite[p.~12 of the preprint]{CGRP}. The primitivity index of the
associated transfer map can be smaller \cite{SPWC}.

\subsection{The maximum and its equality cases}

For \(n\ge2\) use the basis \(e_0,\ldots,e_p\), its dual rows \(e_0^*,\ldots,e_p^*\),
and \(E_{ij}=e_i e_j^*\). Define two pencils \(P_{\mathrm I},P_{\mathrm{II}}\)
by \(P=\Span\{A,T\}\). In both, \(Ae_j=e_{j+1}\) for \(0\le j<p\).
The remaining data are
\begin{equation}\label{eq:forms}
\begin{array}{c|c|c}
 & Ae_p & T\\ \hline
 \mathrm I & 0 & e_0(e_{p-1}^*+e_p^*)\\[2pt]
 \mathrm{II} & -\displaystyle\sum_{j=0}^p e_j & e_0 e_p^*
\end{array}
\end{equation}
In the first pencil \(A\) is nilpotent. In the second it is invertible
and satisfies \(I+A+\cdots+A^n=0\).

\begin{theorem}[Homogeneous Wielandt exponent]\label{thm:main}
For every \(n\ge1\),
\[
 \max_{S\subseteq M\ \mathrm{normal}} i(S)=n^2-n+1.
\]
For \(n\ge3\) the equality cases, up to similarity, are exactly the two
pencils in \eqref{eq:forms}. For \(n=2\) there is one class, represented
by~\(\mathrm I\) with \(p=1\). For \(n=1\) the only normal space is \(M\).
In every equality case with \(n\ge2\), the last deficient layer is a
hyperplane whose trace annihilator is generated by a rank-one matrix.
\end{theorem}

For \(n\ge3\) trace separates the classes. The dimensions of their powers
also distinguish them. At length \(n+1\) they are \(n+2\) and \(n+3\),
respectively. We give both complete dimension sequences in \S\ref{sec:10.2}.

\begin{theorem}[Independent letters]\label{thm:gaps}
Let \(n\ge3\). For normal spaces the two constrained maxima are
\[
 \max_{\dim S\ge3}i(S)=N,\qquad
 \max_{\dim S\ge4}i(S)=N-1.
\]
The only spaces attaining the first maximum, up to similarity, are
\[
      P_{\mathrm I}+\mathbb C E_{10},\qquad P_{\mathrm{II}}+\mathbb C E_{10}.
\]
For either of these spaces \(S\) and its indicated pencil \(P\),
\(\dim S^j=\dim P^{j+1}\) for every \(j\ge1\).
The trace annihilator of \(S^{N-1}\) is a line generated by a rank-one
matrix. The second maximum is attained in dimension four.
\end{theorem}

The extra generator has an intrinsic description. The following
assertions count subspaces of the given endomorphism algebra before
taking the quotient by similarity.

\begin{theorem}[Incidence of the equality cases]\label{thm:inc}
Let \(n\ge3\).
\begin{itemize}
\item For a pencil \(P\) of index \(K\) and any invertible \(C\in P\), the
strict superspaces of \(P\) of index \(N\) are the two distinct spaces
\[
             P+CPC^{-1},\qquad P+C^{-1}PC .
\]
\item For a three-dimensional space \(S\) of index \(N\) and any
invertible \(C\in S\), exactly two pencils of index \(K\) in \(S\)
contain \(C\). They are
\[
             S\cap C^{-1}SC,\qquad S\cap CSC^{-1}.
\]
With \(P=S\cap C^{-1}SC\), one has \(S^j=P^{j+1}C^{-1}\) for all \(j\ge1\).
\end{itemize}
\end{theorem}

At index \(N\) the dimension restriction in Theorem~\ref{thm:gaps}
is essential. For \(n\ge3\) there are uncountably many inequivalent
pencils at \(N\), even with nonnegative generators of a fixed sum.
There are also pencils at \(N\) with no rank-one letter. Every normal
space of index at least \(N\) in this size range contains an invertible
letter. We prove the last assertion in \S\ref{sec:3} and give the
pencil constructions in Appendices~\ref{sec:13} and~\ref{sec:ranks}.

\subsection{Earlier bounds and examples}

Wielandt's bound for the exponent of a primitive nonnegative matrix is
\((n-1)^2+1\) \cite{Wielandt}. For a space spanned by matrix units,
a word is either zero or the unit associated with the endpoints of a
directed walk. Thus the homogeneous problem includes the classical
one. Grouping several edges into one letter can increase the first
full length. In \S\ref{sec:12} we split successive edges of a single graph,
obtaining nested spaces of every dimension \(2\le d\le n+1\) with index
\(K-(d-2)\). The last space is the classical Wielandt example.

The quadratic growth problem for matrix product states originates in
\cite{PGVWC}. Sanz, P\'erez-Garc\'ia, Wolf and Cirac \cite{SPWC}
obtained a general quartic bound and gave an example of index \(N\).
Their Lemma~2(b) gives a useful antecedent of the restriction argument
in \S\ref{sec:1.3}. For a singular letter with a nonzero eigenvalue it
puts all rank-one maps with a prescribed eigenline as image into the
layer of length \(K\). We obtain fullness of the entire layer in this
case, with an improved bound depending on the total multiplicity of
the nonzero spectrum.

Micha{\l}ek and Shitov \cite{MS} obtained a bound of order
\(n^2\log n\). Shitov \cite{Shitov} brought the bound down to
\(n^2+O(n)\). We use the exact-length convention of Remark~1 and
Question~2 of the preprint \cite{ShitovPre}, whose Theorem~3 gives
\(n^2+2n-4\). Our flag construction develops the lexicographic
method of Sections~3 and~4 of that preprint. The proof below uses
neither earlier numerical bound.

The sharp lower bound for \(n\ge3\) is due to Yi Yu
\cite[Theorem~1.2]{Yu}, who proves it over every field. His example
is precisely the first pencil in \eqref{eq:forms}. Indeed, in one-based
indices his generators are
\[
 A_Y=E_{21}+\sum_{i=3}^{n-1}E_{i+1,i}+E_{1n}+E_{2n},
 \qquad B_Y=E_{32}.
\]
The ordered columns
\[
 (e_3,A_Ye_3,\ldots,A_Y^{n-1}e_3)=(e_3,\ldots,e_n,e_1+e_2,e_2)
\]
are a basis, also for \(n=3\). The first generator shifts these columns
and kills the last. The second kills all but the last two and maps
both of those to the first. This gives type~\(\mathrm I\). The numerical
semigroup generated by \(n-1,n\) in Yu's argument reappears in our
classification of pencils with a rank-one letter.

The value in size two was already stated by Czapli\'nski, Micha{\l}ek
and Seynnaeve \cite[following Definition~3.3 in the preprint]{CMS}.
For two letters the length-three case also appears in
\cite[supplementary material, Sec.~V\,A\,1, case (iia)]{SMCK}.
In their notation, exchange the indices so that \(b_{00}=0\) in
the two slices \(be_i e_i^*\) of their equation~(49).
In the ordered basis \(be_1,be_0\) these become, after reordering,
\(e_0(b_{11}e_0^*+b_{10}e_1^*)\) and \(b_{01}E_{10}\).
Diagonal similarity and independent rescaling give type~\(\mathrm I\).
Our equivalence is similarity of spans. For size three the universal
value seven was established in the Lean formalization
\cite[Theorem~1.2]{Omega}.

\subsection{Organization of the proof}

The proof starts from a deficient layer. Testing at length \(N\)
places every possible violation of the bound and every possible
equality case under the same hypothesis. We first rule out entirely
singular spaces. With an invertible letter \(C\), the normalized layers
\(V_jC^{-j}\) are nested. The extra directions supplied by conjugating
one layer into the next can be counted in \([C,M]\). When this count
exhausts \([C,M]\), the deficient layer must consist of the traceless
matrices. Trace duality then gives a second count at complementary
lengths. The resulting bound on short commutators forces \(\dim S=2\)
by evaluation at a single eigenline.

The main difficulty after this reduction is to find a rank-one letter.
If a singular letter has nonzero spectrum, its two kernel lines
determine the missing functional at length \(N\). We propagate this
information back to the first few layers. If every singular letter is
nilpotent, the flag supplies the multiplicities of the roots of the
determinant on the pencil. Three or more roots are excluded by
comparing kernels. With two roots we use both orders on the two letters.
In the case of two full cycles the first length at which the sum of the
word ranks exceeds \(n\) produces two circular counts with identical
margins. Their difference forces too many independent short words.

The second test starts one layer earlier. At length \(N-1\), with at
least three letters, the commutator estimate allows one more dimension.
We prove \(\dim S=3\) and \(\dim S^2=4\), then recover a pencil by
intersecting \(S\) with a conjugate. The key local step is that the
intersection \(P\) satisfies \(PC^{-1}P=P\). This explains why all the
dimensions are shifted by exactly one.

\begin{center}
\small
\begin{tabular}{@{}p{.25\linewidth}p{.41\linewidth}p{.24\linewidth}@{}}
\hline
\textit{Hypothesis} & \textit{Main deduction} & \textit{Where proved}\\ \hline
\(i(S)\ge N\), \(n\ge3\) & Invertible letter and short commutator bounds
 & \S\ref{sec:1}, \S\ref{sec:3}, \S\ref{sec:4}\\
\(V_N\ne M\) & Pencil with \(\dim V_j=j+1\) through \(n-2\)
 & \S\ref{sec:5}\\
\(V_N\ne M\), a nonnilpotent singular letter & A rank-one letter
 & \S\ref{sec:6}\\
\(V_N\ne M\), all singular letters nilpotent & A rank-one letter by the determinant and word counts
 & \S\ref{sec:7}--\S\ref{sec:9}\\
Pencil with a rank-one letter & Theorem~\ref{thm:main} and the two profiles
 & \S\ref{sec:2}, \S\ref{sec:10}\\ \hline
\(V_{N-1}\ne M\), \(\dim S\ge3\) & Recovery and incidence of pencils
 & Theorem~\ref{thm:main}, \S\ref{sec:4}, \S\ref{sec:5.1}, \S\ref{sec:11}\\
\(\dim S\ge4\) & Sharpness by splitting edges
 & \S\ref{sec:12}\\ \hline
\end{tabular}
\end{center}

\subsection{Conventions and elementary observations}

Throughout, \emph{generic} means on a nonempty Zariski open subset of
the parameter space in question. In a complex vector space finitely
many nonvanishing conditions on nonzero polynomials can be imposed
simultaneously, since the product is nonzero. In particular a generic
rank is the maximal rank, as witnessed by a minor.

Unless we are establishing normality for an example, we assume it.
A common invariant subspace of the letters is invariant under all words,
hence under \(M\). Thus \(S\) is irreducible. Looking at the outer
letters of a full layer gives \(SE=E\) and \(E^*S=E^*\).
Applying these equalities to the two factors of rank-one maps gives
\(SM=MS=M\). In particular fullness persists. This proves that the
maximum in Theorem~\ref{thm:main} is also the least universal full
length \(w(n)\) of \cite{ShitovPre}. Arbitrary generating sets can be
replaced by finite bases of their spans.

For a nonzero subspace \(D_0\subseteq E\), put \(H_j=\sum_{a=0}^j V_a D_0\).
Then \(H_{j+1}=H_j+SH_j\), so irreducibility forces strict growth until
\(H_j=E\). In particular
\begin{equation}\label{eq:reach}
 \sum_{a=0}^{n-\dim D_0} V_a D_0=E.
\end{equation}
The same holds for rows. Transposing every letter transposes every
layer, since all word orders occur. The case \(n=1\) is immediate with
the positive-length convention. Henceforth \(n\ge2\), so \(\dim S\ge2\).

For a matrix \(C\), its \emph{eventual rank} means \(\rank C^n\), equivalently the total
algebraic multiplicity of the nonzero eigenvalues by Jordan form. This is the degree in
\(z\) of \(\det(I-zC)\), by factoring into \(1-z\lambda\) with multiplicities. We use
formal series at zero with denominators nonzero there. Each coefficient of a product uses
only finitely many coefficients of the factors. Products of matrices are written in
ordinary matrix order. When specifying a sequence in order of application, we explicitly
use the first symbol for the first operation on a column. Angle brackets denote linear
span for vectors and matrices, and the additive monoid of nonnegative sums for positive
integers. Inclusions \(\subset,\supset\) allow equality. We use \(\subsetneq,\supsetneq\)
for strict inclusions.

We repeatedly use two elementary obstructions. If \(E=\bigoplus_{a\in\mathbb Z/h\mathbb
Z}E_a\) with \(h\ge2\) and all summands nonzero, and \(S E_a\subseteq E_{a+1}\) for each
\(a\), then \(V_j E_a\subseteq E_{a+j}\ne E\) for every \(j\), precluding normality. The
dual version follows by transposition. Also, if \(0\ne x\in E,\ 0\ne l\in E^*\) and a
proper space contains all maps killing \(x\) and all maps with image in \(\ker l\), then
it is exactly \(\{H:lHx=0\}\). Indeed choose \(u\) with \(lu=1\). A matrix \(H\) in this
hyperplane decomposes as \(ulH+(I-ul)H\) in those two spaces. The defining functional has
trace representative \(xl\), of rank one.

\section{Growth of restrictions along a flag}\label{sec:1}

We first allow singular letters without any restriction on their
ranks. An ordering of a basis associates a finite directed graph to
\(S\), each vertex having one outgoing edge. Its cycles give input
subspaces on which restrictions of words grow monotonically in total
dimension. The transient vertices measure the cost of extending these
restrictions to \(E\).
\subsection{A flag from an ordered basis}\label{sec:1.1}

Choose an ordered basis of letters for \(S\). In this section words are listed in order of
application, so a word \((L_1,\ldots,L_j)\) has matrix \(L_j\cdots L_1\). For \(x\ne0\),
apply the first letter that does not kill it, repeat on the resulting vector, and let
\(\lambda(x)\) be the infinite sequence of choices. This always continues since there is
no common kernel. Its prefix of length \(j\) is the lexicographically first word of that
length nonzero on \(x\). Indeed every earlier word kills at the first differing position.

There are at most \(n\) distinct sequences. For any finite collection of different
sequences, choose prefixes long enough to distinguish them. Vectors realizing the
sequences are linearly independent by applying the prefix for the least sequence to a
purported dependence, and continuing. Write \(\Lambda\) for this finite ordered set and
\(\tau=|\Lambda|\). The shift \(\sigma\) dropping the initial letter maps \(\Lambda\) into
itself. We call the elements of \(\Lambda\) \emph{labels}. A label is
\emph{cyclic} if it lies on a cycle of \(\sigma\), and \emph{transient}
otherwise. Let \(h\) be the least length distinguishing all labels by their prefixes. Then
\(h\le\tau-1\). In fact the partitions by successive prefix lengths start with a single
class. If successive partitions coincide, the shift maps every class into a single class
of that same partition, so the partition already distinguishes the infinite sequences.

For \(\lambda\in\Lambda\) let \(D_\lambda\) consist of zero and the vectors with sequence
at least \(\lambda\), and \(D_\lambda^+\) of zero and those with sequence strictly
greater. These are linear spaces. Indeed the former is the intersection of kernels of
words of length \(h\) strictly earlier than the prefix of \(\lambda\), and the latter
includes that prefix among the kernel conditions. They form a flag with positive
successive dimensions \(r_\lambda=\dim(D_\lambda/D_\lambda^+)\) summing to \(n\). The
first letter of \(\lambda\) induces an injection of this quotient into the quotient at
\(\sigma\lambda\). Indeed it kills a vector having larger first letter, shifts a larger
sequence with equal first letter to a larger tail, and sends a vector of sequence exactly
\(\lambda\) to one of sequence exactly \(\sigma\lambda\).

On a cycle of length \(\ell\) all these dimensions equal a common \(r\). Put \(t=\ell r\).
At each cyclic label \(\lambda\) there is a complement \(F_\lambda\) to \(D_\lambda^+\) in
\(D_\lambda\) carried isomorphically to \(F_{\sigma\lambda}\) by the first letter. To see
this, take the stable image of the product along a full period acting on \(D_\lambda\). It
acts invertibly on the quotient and nilpotently on the later space since a repeated prefix
of length at least \(h\) kills that space. The stable image therefore has dimension \(r\)
and is complementary. The first letter intertwines the two period maps by associativity,
so it takes the stable image into the next stable image. It is injective there by the
induced map on quotients, and hence is an isomorphism by equal dimensions. We call these
complements phases. The phases at distinct labels form a direct sum, since the least label
with a nonzero component of any putative relation survives modulo its later space.

\subsection{Restrictions and extension along the flag}\label{sec:1.2}

\begin{lemma}[Restriction to a cycle]\label{lem:restr}
For a cycle as above, all the restriction spaces \(V_j|_{F_\lambda}\) are full in
\(\Hom(F_\lambda,E)\) for
\[
  j\ge nt-\ell .
\]
If the sum of the restriction dimensions at length one is \(\ell+g\),
the threshold can be replaced by \(nt-\ell-(g-1)\). Both assertions
hold for any cyclic list of \(\ell\) spaces of dimension \(r\), with
\(t=\ell r\), provided specified letters map each space isomorphically
onto its successor. They also hold for rows under right multiplication.
\end{lemma}
\begin{proof}
Write \(a_\lambda:F_\lambda\to F_{\sigma\lambda}\) for the specified
isomorphisms. The inclusion
\[
  V_{j+1}|_{F_\lambda}\supseteq (V_j|_{F_{\sigma\lambda}})a_\lambda
\]
makes the sum of the dimensions nondecreasing. This sum starts at
\(\ell\) and eventually equals \(nt\) by normality. Equality of two
consecutive sums makes every inclusion an equality. Multiplication on
the output side by \(S\) would then give equality at every later step.
Thus the sum grows by at least one at every step until full. Counting
from length zero or from length one proves the two bounds.
Transposition proves the assertion for rows.
\end{proof}

For each label \(\mu\), let \(b_\mu\) be the number of shifts until it reaches its cycle,
with parameters \((t_\mu,\ell_\mu)\). Let \(q_\mu\) be the least nonnegative length whose
prefix for \(\mu\) kills every vector in \(D_\mu^+\). Equivalently it distinguishes that
label from every larger one. The largest label has \(q_\mu=0\), and \(q_\mu\le h\) for all
labels. Write \(\lambda=\sigma^{b_\mu}\mu\). The prefix of \(\mu\) of length
\[
  m_\mu=\max\{q_\mu,\ b_\mu+q_\lambda\}
\]
kills \(D_\mu^+\), maps \(D_\mu\) into the cyclic complement at its final label and is
injective on the corresponding quotient. Indeed after \(b_\mu\) letters the image is in
\(D_\lambda\), and the remaining prefix kills its later part and transports the cyclic
complement. The injections on quotients give the rank statement.

\begin{proposition}[Flag bound]\label{prop:flag}
With the preceding data,
\begin{equation}\label{eq:1}
  i(S)\le \max_{\mu\in\Lambda}\big(nt_\mu-\ell_\mu+m_\mu\big).
\end{equation}
\end{proposition}
\begin{proof}
For a common length at least this maximum, linear combinations of the prefix just
constructed followed by words of the remaining length realize every prescribed map from
\(D_\mu/D_\mu^+\) to \(E\) while killing \(D_\mu^+\). Here we use Lemma~\ref{lem:restr}
and extend a prescribed linear map on a subspace to the entire cyclic complement. Starting
at the largest label and proceeding downwards, correct the difference from a desired map
at each successive quotient. The correction kills the already matched later space, so the
resulting sum agrees with the desired map on \(E\).
\end{proof}

For a label \(\mu\) leading to a cycle of length \(\ell\) and size
\(t=\ell r\),
\[
  b_\mu\le n-t,\qquad h\le \ell+n-t-1.
\]
The first inequality counts noncyclic labels before arrival, each contributing at least
one dimension away from the cycle. The second inequality counts its \(\ell\) labels and at
most \(n-t\) other labels. Since \(m_\mu\le b_\mu+h\), the corresponding term in
Proposition~\ref{prop:flag} is at most
\begin{equation}\label{eq:2}
  nt+2(n-t)-1=n^2-(n-2)(n-t)-1.
\end{equation}
In particular a basis with every cycle of size at most \(n-1\) proves \(i(S)\le K\). If
every size is at most \(n-2\), it proves \(i(S)\le n^2-2n+3\). If \(n\ge3\) and every size
is below \(n\), equality at \(K\) requires a cycle of size \(n-1\), exactly one transient
label, \(h=\ell\), and \(q_\lambda=\ell\) at the point where the transient enters the
cycle. In fact equality in \eqref{eq:2} requires \(t=p\) and \(m_\mu=\ell+1\), whereas
\(h\le\ell\). Thus \(b_\mu=1\) and \(q_\lambda=\ell=h\), accounting for the one dimension
outside that cycle.

\subsection{Consequences for singular letters}\label{sec:1.3}

\proofstep{Entirely singular spaces}
Every entirely singular normal space satisfies the universal estimate \(i(S)\le K\).
Indeed, a cycle with \(t=n\) gives a direct sum decomposition of \(E\) into its cyclic
complements. Number the letters from zero and take the linear combination with
coefficients \(z^j\) for letter number \(j\). On each input complement, divide by the
power corresponding to its first letter. The resulting operator is polynomial in \(z\)
with constant term the direct sum of the first-letter isomorphisms permuting the
complements. Its determinant has nonzero constant term, hence is nonzero for some nonzero
\(z\), a contradiction.

\proofstep{Intermediate eventual rank}
If \(C\in S\) has eventual rank \(t\) with \(1\le t<n\), the contribution of the constant
cycle for a basis starting with \(C\) has size \(t\), and every other cycle has size at
most \(n-t\). In particular \(i(S)\le K\). Indeed the least label is constant, and its
later space is precisely the generalized zero eigenspace. There is also the direct
estimate
\begin{equation}\label{eq:3}
  i(S)\le nt-1+2(n-t).
\end{equation}
Write \(m=n-t\). The image of \(C^m\) is the invertible part since all zero Jordan blocks
have size at most \(m\). Restriction there is full at \(nt-1\) by Lemma~\ref{lem:restr}.
Hence \(V_{nt-1+m}\) contains \(M C^m\). For \(R=\row(C^m)\), we have \(RC=R\), so \(R
V_a=R C V_a\subseteq R V_{a+1}\) for \(a\ge0\). Equality at a proper subspace would make
it invariant under right multiplication by \(S\), which is impossible since it contains
\(R\ne0\). Starting at dimension \(t\), this gives \(R V_m=E^*\), whence \((M
C^m)V_m=E\otimes(R V_m)=M\). This proves \eqref{eq:3}. For \(t=p\), if \(V_N\ne M\), this
argument also proves
\begin{equation}\label{eq:4}
  V_N\supset M C,\qquad V_N x\ne E\quad(0\ne x\in\ker C).
\end{equation}
Indeed \(M C\) is exactly the kernel of evaluation at \(x\).

\subsection{Counting prefixes and the exceptional cycle}\label{sec:1.4}

\proofstep{Counting prefixes}
Call a cycle \emph{full} if its size \(t\) equals \(n\). In a full cycle, repeat the
period \(r\) times to obtain a circular string of length \(n\). The number of occurrences
of an application prefix \(w\) equals the increase in dimension of the sum of row spaces
on adjoining its product to those of all earlier words of that length. Indeed, the common
kernel changes from the vectors with prefix at least \(w\) to those with prefix strictly
greater, in both cases including zero. The change in nullity is the sum of the
\(r_\lambda\) for labels with prefix \(w\), as claimed.

By \eqref{eq:2} and \eqref{eq:3}, an index greater than \(K\) would
require every singular member to be nilpotent and every ordering of
every basis, also on the dual space, to give a full cycle.
In such a cycle the rank of the first letter equals the sum of the dimensions of the
phases where it is chosen, since it kills the other phases and maps the chosen ones to
distinct summands. In particular the degree in that letter of the determinant of a generic
linear combination equals its rank. The coefficient is nonzero by the same scaling
argument as above, and the degree cannot exceed the rank by multilinearity of the
determinant. Explicitly, in a pencil with first letter \(B\) of rank \(r\) and other
letter \(C\), divide the columns of \(B+zC\) corresponding to phases choosing \(C\) by
\(z\). There are \(n-r\) of these columns, and the resulting determinant is polynomial
with nonzero constant term by the direct sum of phase isomorphisms. Thus the order of the
determinant at the projective direction \(B\) is exactly \(n-r\).

\begin{lemma}[The exceptional cycle]\label{lem:exception}
Assume \(n\ge3\), \(V_N\ne M\), and that the first basis letter
\(B\) is nilpotent. Unless there is a full cycle, there is just one
cycle of size \(p\) and one transient label. Its entry point on the
cycle has application period \(A^{\ell-1}B\) with \(\ell\ge2\), where
\(A\) is a later letter. The transient label is the largest label.
Moreover,
\[
  r=\rank B=p/\ell,\qquad \rank A\ge n-r>r.
\]
The sum of the restriction dimensions on this cycle grows by exactly
one at every step until full.
\end{lemma}

\begin{proof}
In the absence of a full cycle, \eqref{eq:2} forces a cycle of size \(p\) with a single
transient \(\mu\), and \(q_\lambda=\ell\) at \(\lambda=\sigma\mu\). A larger label agrees
with \(\lambda\) for \(\ell-1\) positions. Two different cyclic labels cannot do this
since their length-\(\ell\) prefixes are rotations with identical letter counts, so the
last letters would agree as well. The larger one must be \(\mu\).

If \(\ell=1\), the cyclic label is the least and starts with \(B\), impossible by
nilpotence. If \(\ell\ge2\), the shift identity forces the period from \(\lambda\) to be
\(A^{\ell-1}B\), with \(A\) later than \(B\). Indeed the first \(\ell-1\) cyclic symbols
and the first transient symbol agree, while the last cyclic symbol precedes them. These
are the only two initial letters, and \(B\) occurs since it is nonzero. The transient is
the largest label, since the periodic rotations all encounter the earlier letter before it
does. The sole phase choosing \(B\) has dimension \(r=p/\ell\), whence \(\rank B=r\). The
letter \(A\) maps the other cyclic phases onto distinct complements, omitting
\(F_\lambda\). It sends a vector of the transient label to one of label \(\lambda\),
independent of those images by the flag. Thus
\[
  \rank A\ge(\ell-1)r+1=n-r>r .
\]
In particular a first nilpotent letter of rank \(>p/2\) always gives a full cycle in this
situation.

In this exceptional configuration the sum of the restriction dimensions around the cycle
increases by exactly one at each step until full. A larger increase would give fullness of
all cycle restrictions by \(np-\ell-1\). Since every prefix length in \eqref{eq:1} is then
at most \(\ell+1\), this would give \(V_N=M\).
\end{proof}

\section{Pencils containing a rank-one letter}\label{sec:2}

Write \(S=\Span(C,B)\) with \(B=u v\), \(u\) a nonzero column, \(v\) a nonzero row.
Normality forces both \((C^j u)_{j=0}^p\) and \((v C^j)_{j=0}^p\) to be bases, since their
spans are invariant on the respective sides. We call these the cyclicity conditions. They
persist under replacing \(C\) by \(C+tB\), also directly by triangular changes of basis.
Put
\[
  f_s=v C^{s-1}u,\qquad m=\min\{s\ge1:f_s\ne0\}.
\]
Thus \(1\le m\le n\). Scale \(B\) so that \(f_m=1\).

\begin{proposition}[Rank-one pencils]\label{prop:rankone}
For \(n\ge3\) a normal pencil containing a rank-one letter satisfies
\[
  i(S)\le
  \begin{cases}
  m(n-1)+n,&m\le p,\\
  K,&m=n.
  \end{cases}
\]
Equality at \(K\) holds precisely for the following two forms, allowing the indicated
choice of the other generator \(A=C+tB\) and imposing the cyclicity conditions. The data
are up to change of coordinates and choice of generators. The normalization in \S\ref{sec:10}
removes the free parameters.

\begin{itemize}
\item[\(\mathrm I\)] \(m=p\), \(A^n=0\), \(vA^{p-1}u=1\), \(v A^p u=\beta\), with all
earlier moments zero and \(\beta\ne0\).
\item[\(\mathrm{II}\)] \(m=n\), \(vA^{p}u=1\) with all earlier moments zero, and for some
\(\alpha\ne0\)
\[
  \det(I-zA)=\frac{1-a z^{n+1}}{1+\alpha z},
  \qquad a=(-\alpha)^{n+1}.
\]
\end{itemize}
\end{proposition}

These are explicit matrices. In the basis \(e_j=A^j u\), \(0\le j\le p\), take \(u=e_0\)
and the displayed moments for the entries of \(v\). The first \(p\) columns of \(A\) shift
one step. The last is given by the characteristic polynomial, which is \(x^n\) in I and
\((x^{n+1}-a)/(x+\alpha)\) in II. Row cyclicity follows in I from \(\beta\ne0\) and the
nilpotent shift, and in II from the anti-triangular moment matrix. In particular I with
\(\beta=1\) attains the claimed value in every such size.

We prove Proposition~\ref{prop:rankone} in \S\ref{sec:2.1}--\S\ref{sec:2.4}.
The two equality cases have different shortest returns. In the first
case deficiency forces a generator with zero \(n\)-th power. In the
second case it forces a generator with scalar \((n+1)\)-st power.
\subsection{Return times and a dimension obstruction}\label{sec:2.1}

Let \(\Gamma\) be the additive monoid generated by the positive \(s\) with \(f_s\ne0\),
including the empty sum zero. Since \(B C^{s-1} B=f_s B\), the space \(W_j=V_j u\) is
given by
\begin{equation}\label{eq:5}
  W_j=\Span\{C^{j-s}u:s\in\Gamma,\ 0\le s\le j\}.
\end{equation}
Also \(V_k\) is spanned by \(C^k\) and the products \(C^i B C^j\) for \(i,j\ge0\) with
\(k-1-i-j\in\Gamma\). Both claims follow by cutting words at occurrences of \(B\), and
inserting the returns for any prescribed sum. These formulas apply to every choice of the
other generator separately.

The inclusion \(W_j\subset W_{j+m}\) follows by inserting \(B C^{m-1}\) on the input.
Equality propagates by multiplication by \(S\), so the dimension increases strictly until
fullness. Starting at dimension one at \(j=0\) gives \(W_{mp}=E\). Then \(W_j=E\) for
\(j\ge mp\) since \(SE=E\). At \(k\ge mp+n\), the spaces \(W_{k-j-1} v C^j\) for \(0\le
j\le p\) together give \(M\) inside \(V_k\).

The same estimate holds in any normal space containing \(B\) if \(m\) denotes the least
positive \(s\) with \(v V_{s-1}u\ne0\). Indeed \(m\le n\) by cumulative reachability, one
inserts a return with nonzero scalar, and the cuts at \(j=0,\ldots,p\) use the rows of \(v
V_j\), which cumulatively span. This proves the claimed estimate for \(m\le p\), with a
gap of at least \(p\) below \(K\) when \(m\le p-1\).

For \(m=p\), if \(V_N\ne M\) then \(W_{p^2-1}\ne E\) by this same argument at \(k=N\). For
\(m=n\) we will prove the necessary condition \(W_{np-1}\ne E\) below. In either situation
\begin{equation}\label{eq:6}
  W_{mp-1}\ne E\quad\Longrightarrow\quad
  \dim W_{im+m-1}=i+1\quad(0\le i\le p-1).
\end{equation}
There are \(p\) strictly increasing dimensions bounded above by \(p\). Under this
deficiency hypothesis with \(m\in\{p,n\}\), when \(C\) is invertible and \(n\ge3\),
\eqref{eq:5} and \eqref{eq:6} at \(2m-1\) yield
\begin{equation}\label{eq:7}
  C^{s}=a_0 I+b_0 C^{s-m}\quad
  \text{if }m<s<2m,\ f_s\ne0.
\end{equation}
Indeed \(C^{-s}u\) is a combination of \(u,C^{-m}u\), which are independent. Dependence
would make \(C^m\) scalar by cyclicity. For \(m=n\) this would give only returns divisible
by \(n\), so \(vV_j u=0\) unless \(n\mid j+1\), contrary to persistence. For \(m=p\),
cyclicity already excludes a scalar \(C^p\). In \(C^{-s}u=c u+d C^{-m}u\), we have
\(c\ne0\) since otherwise \(C^{s-m}\) would be scalar by cyclicity, impossible for
\(0<s-m<n\). Multiplying by \(C^s\), solving for \(C^s u\), then applying all powers of
\(C\) to the cyclic vector identity gives \eqref{eq:7} with \(a_0=1/c\).

\subsection{The rational function of the returns}\label{sec:2.2}

Put
\[
  \begin{gathered}
  q(z)=\det(I-zC),\qquad g(z)=z v\operatorname{adj}(I-zC)u,\\
  f(z)=\sum_{s\ge1} f_s z^s=zv(I-zC)^{-1}u=g(z)/q(z).
  \end{gathered}
\]
The determinant formula for a rank-one perturbation gives
\begin{equation}\label{eq:8}
  q_{C+tB}=q-tg,\qquad g_{C+tB}=g.
\end{equation}
Indeed multilinearity in the columns makes the determinant affine in \(t\), and the
cofactor expansion gives linear term \(-tg\). Evaluating the perturbation by \(t+s\) in
one and in two steps gives the second identity by comparison at \(s\). In particular \(m\)
and \(f_m\) persist. Both polynomials have degree at most \(n\), at least one has degree
\(n\), and they are coprime. Otherwise after cancellation both degrees are less than
\(n\). Writing the reduced denominator as \(1+\sum_{j=1}^{n-1} d_j z^j\), comparison of
coefficients at \(z^{n+i}\) for \(i\ge0\) would give
\[
  v C^i (C^{n-1}+d_1 C^{n-2}+\cdots+d_{n-1}I)u=0.
\]
This contradicts both cyclicity conditions.

For a normal pencil, generically in \(t\) the matrix \(C+tB\) is invertible and each of
its powers with exponent \(1,\ldots,n\) has distinct eigenvalues. Invertibility follows
from \eqref{eq:8} and the degree statement. The rational function \(q/g\) is nonconstant,
so outside finitely many parameter values its finite level sets have no repeated points,
by differentiation.

For every nontrivial root of unity \(\xi\) of order at most \(n\), the functions
\(q(z)/g(z)\) and \(q(\xi z)/g(\xi z)\) differ. Otherwise the Taylor series for \(f\)
would be supported on multiples of the order \(d\) of \(\xi\). For each \(j\), all of \(v
V_j u\) would then vanish unless \(d\mid j+1\), by cutting at the rank-one letters. This
contradicts persistence. Each equality of values for such a pair of rational functions
thus occurs at only finitely many points. Coprimality ensures no poles are counted as
roots of \(q-tg\). Removing these finitely many parameter values proves the assertion,
since the nonzero roots of \(q-tg\) are the reciprocals of the eigenvalues and equality of
their \(j\)-th powers would give a ratio with order dividing \(j\).

\subsection{The penultimate possible return length}\label{sec:2.3}

Suppose \(V_N\ne M\) and choose a generic \(C\) as in \S\ref{sec:2.2}. Write \(Y=C^{-p}\) and
\[
  H=\Span\{u,Yu,\ldots,Y^{p-1}u\}.
\]
This is a hyperplane since \(C\) has simple spectrum, \(u\) has nonzero coordinates at all
its eigenlines by cyclicity, and the eigenvalues of \(Y\) are distinct. For each \(0\le
l\le p-1\), \eqref{eq:5} and \eqref{eq:6} imply
\begin{equation}\label{eq:9}
  C^{-(p^2-1-l)}W_{p^2-1-l}=H.
\end{equation}
Indeed these normalized spaces are nested by \eqref{eq:5}, contain the indicated \(p\)
vectors since \(p^2-1-l\ge p(p-1)\), and the largest has dimension \(p\).

Take a nonzero \(x\) killed by the rows \(v C^j\) for \(0\le j<p\). Then \(v C^p x\ne0\).
The space \(V_N\) contains all matrices killing \(x\) from the cuts \(W_{N-1-j}v C^j\) for
\(0\le j<p\), because those column spaces are full. Its evaluation on \(x\) must therefore
be proper. The cut \(j=p\) already contributes the hyperplane \(C^{p^2-1}H\) to that
evaluation. By \eqref{eq:9}, if \(v C^{p+l}x\ne0\) for any \(1\le l\le p-1\), the cut
\(j=p+l\) contributes \(C^{p^2-1-l}H\) as well. This would require \(C^l H=H\), impossible
since \(u\in H\) is cyclic for \(C^l\). We have proved
\[
  v C^{p+l}x=0\qquad (1\le l\le p-1).
\]
Writing \(q=1+q_1z+\cdots+q_nz^n\), Cayley--Hamilton successively gives \(q_l=0\) for
\(1\le l\le p-1\). At step \(l\) the term with coefficient \(q_l\) multiplies the nonzero
scalar \(v C^p x\), and all other terms vanish.

Hence \(q=1+d z^p+e z^n\), \(g=z^p+\beta z^n\), and \eqref{eq:8} lets us take \(A=C+dB\)
with \(A^n=aI\) for some \(a\). Its moments give the row \((0,\ldots,0,1,\beta)\) in the
cyclic basis. In the first \(p\) rows \(v A^j\), \(0\le j<p\), the only possible nonzero
positions are \(p-1-j,p-j\), with coefficients \(1,\beta\). In particular their common
kernel has a generator \(x'\) with last coordinate one. As before \(V_N\) contains all
maps killing \(x'\). The cut \(j=p\) now contributes on \(x'\) a space containing
\[
  \Span\{A^{p^2-1-ip}u:0\le i\le p-1\}.
\]
If \(a\ne0\), this is exactly the first \(p\) coordinate space since \(p^2-1\equiv0\pmod
n\) and \(-p\equiv1\pmod n\). Since \(x'_p=1\), the pure power \(A^N=a^p I\) supplies the last direction.
This contradicts nonfullness. Hence \(a=0\). Row cyclicity then requires \(\beta\ne0\), proving
necessity of type~\(\mathrm I\).

Conversely, in I the return monoid is generated by \(p,n\). Every integer at least
\(p(p-1)\) is a sum of these generators, since \(lp+r=(l-r)p+rn\) for \(0\le r<p\), \(l\ge
p-1\). The preceding integer is absent, since its residue forces at least \(p-1\) copies
of \(n\), and \((p-1)n>p(p-1)-1\). At length \(K\), every product \(A^i B A^j\), \(0\le
i,j\le p\), is available by \eqref{eq:5} and its word version, because \(N-2p=p(p-1)\).
They form a basis. At length \(N\) the product with \(i=j=p\) is absent and every longer
endpoint or pure power vanishes. This proves equality.

\subsection{The longest possible first return}\label{sec:2.4}

Here \(g=z^n\) since the numerator has degree at most \(n\) and leading moment \(f_n=1\).
Write \(q_n=[z^n]q\). By \eqref{eq:8} the choice \(D=C+q_nB\) cancels the top coefficient
and is the unique singular generator in \(C+\mathbb C B\). If \(D\) were nilpotent then
its only return length would be \(n\), by the moments and \(D^n=0\). Cutting words at
\(B\) would give \(v V_j u=0\) unless \(n\mid j+1\), contradicting persistence. Thus its
eventual rank \(t\) lies in \([1,p]\), and \eqref{eq:3} gives \(i(S)\le K-(n-2)(p-t)\). If
\(V_N\ne M\), then \(i(S)\ge K\), forcing \(t=p\) since \(n\ge3\). For \(0\ne x\in\ker D\)
we have \(vx\ne0\), for otherwise \(Sx=0\). Hence \(Sx=\mathbb C u\), and \eqref{eq:4}
gives
\[
  W_{np-1}=V_{N-1}u=V_{N-1}Sx=V_Nx\ne E .
\]
This proves the claimed hypothesis of \eqref{eq:6} before the return calculation for a
generic invertible \(C\).

Choose a generic invertible \(C\) again. The coefficients below degree \(n\) are the same
in \(q_C\) and \(q_D\) by \eqref{eq:8}, so \(q_p\ne0\) since \(D\) has eventual rank
\(p\). Let \(h\) be the least positive index below \(n\) with \(q_h\ne0\). Then
\(f_{n+h}=-q_h=\alpha\ne0\) by \(f=z^n/q\), with no other returns strictly between \(n\)
and \(n+h\). Since \(n<n+h<2n\), \eqref{eq:7} gives \(C^{n+h}=a_0 I+b_0 C^h\) with
\(a_0\ne0\). Cyclicity makes the characteristic polynomial the minimal polynomial.
Reversing the divisibility of \(x^{n+h}-b_0 x^h-a_0\) by this polynomial gives
\[
  1-b_0 z^n-a_0 z^{n+h}=q(z)(1+\alpha z^h).
\]
Indeed \(\deg q=n\), so the quotient has degree \(h\), and comparison through order \(h\)
gives the displayed factor. At all its \(h\) distinct roots we have \(z^n(b_0+a_0
z^h)=1\), so all their \(n\)-th powers coincide. These roots form a nonzero scalar times
all \(h\)-th roots of unity, giving \(h\mid n\). Both sides divided by \(1+\alpha z^h\)
now yield a power series in \(z^h\), so \(q_p\ne0\) gives \(h\mid p\). Since \(p=n-1\), we
have \(h=1\).

Using \eqref{eq:8} once more, subtract the \(z^n\) term in the product \((1+\alpha z)q\)
by changing the other generator. We get
\[
  (1+\alpha z)\det(I-zA)=1-a z^{n+1}.
\]
Evaluation at \(-1/\alpha\) yields \(a=(-\alpha)^{n+1}\). This is II.

Conversely in II,
\[
  f(z)=\frac{z^n(1+\alpha z)}{1-a z^{n+1}},\qquad A^{n+1}=aI.
\]
The return monoid is generated by \(n,n+1\), since the indices are \(n+i(n+1)\) and
\((i+1)(n+1)\) for \(i\ge0\). The same residue argument as for I gives all integers at
least \(n(n-1)\), so for \(k\ge n(n-1)+2p+1\) every tensor \(A^i B A^j\), \(0\le i,j\le
p\), occurs up to a nonzero scalar by the word description, proving normality. Removing
the degree-\(n\) term of \(q_A=\sum_{i=0}^n(-\alpha z)^i\) by a multiple of \(B\) leaves
degree \(p\), so \eqref{eq:3} gives \(i(S)\le K\). By \eqref{eq:5} the normalized space
\(A^{-(N-1)} W_{N-1}\) is contained in the span of \(A^i u\), \(0\le i\le p-1\). Indeed a
sum \(i n+j(n+1)\le np-1\) has \(i\le p-1\), and \(A^{-n}=a^{-1} A\). For the singular
generator \(D\in A+\mathbb C B\) and \(0\ne x\in\ker D\), we again have \(V_N x=W_{N-1}\).
Thus \(V_N\ne M\), proving Proposition~\ref{prop:rankone}.

\subsection{Size two}\label{sec:2.5}

Any normal space in size two contains an invertible member. Otherwise all nonzero matrices
have rank one. Any two with independent columns and independent rows would have invertible
sum. Fixing one of the rank-one matrices, the space must therefore be contained in the
union of the subspace with its image line and the subspace with its kernel line. A vector
space cannot be the union of two proper subspaces, so normality fails. With an invertible
member, dimensions grow strictly to fullness since equality \(V_{j+1}=V_j C\) propagates.
Thus \(i\le3\), with equality requiring a pencil.

In a normal pencil there must be a nonzero trace, since two traceless generators square to
scalars and anticommute modulo scalars by Cayley--Hamilton, giving \(\dim V_2\le2\)
contrary to strict growth. Take a traceless generator \(T\ne0\) and an independent \(C\)
of nonzero trace. If \(T\) is invertible, then \(T^2=-(\det T)I\) and \(C^2=(\tr C)C-(\det
C)I\) give \(I,C\in V_2\). Polarizing the same identity gives \(CT+TC=(\tr C)T+\tr(CT)I\),
so \(T,CT\in V_2\). The four matrices \(I,C,T,CT\) span the unital algebra. Indeed,
replacing \(TC\) by the expression with \(-CT\) lowers the number of inverted pairs in the
word of the same length, and the other terms and the square reductions shorten the word.
Thus induction on length and then inversions gives the assertion. Normality makes this
algebra full, hence \(V_2=M\).

If \(T\) is singular, then \(T^2=0\) and \(\dim V_2\le3\), so strict growth gives \(\dim
V_2=3,\ i(S)=3\). In Type I with \(\beta=1\), \(p=1\), the tensors \(A^i B A^j\), \(0\le
i,j\le1\), again form a basis because the columns are \(e_0,e_1\) and the rows are
\(e_0^*+e_1^*,e_0^*\). The return monoid contains every nonnegative integer. At length
three all occur, whereas at length two the corner \(i=j=1\) has residual \(-1\) and the
pure power vanishes.

\begin{remark}
The hypothesis \(n\ge3\) in the three-dimensional classification cannot
be dropped. In size two let \(D_t=\operatorname{diag}(1,t)\) for real
\(t>1\), and \(S_t=\{X:\tr(D_tX)=0\}\). The letters \(E_{01},E_{10}\)
give both diagonal units in \(S_t^2\), and multiplying either by
\(\operatorname{diag}(t,-1)\in S_t\) supplies its own line. Thus every
\(S_t\) has index two. Similarity would identify the annihilator lines
\(\mathbb C D_t\), so the ratio of the two eigenvalues, up to inversion,
distinguishes all these spaces.
\end{remark}

\section{The gap for entirely singular spaces}\label{sec:3}

\begin{proposition}[Singular spaces]\label{prop:singular}
Let \(n\ge3\). If \(S\) is normal and every letter is singular, then
\(i(S)\le N-1\).
\end{proposition}

Assume the hypotheses of Proposition~\ref{prop:singular}. The restriction argument for
eventual rank \(p\) first gives \(V_N=M\). To exclude \(i(S)=N\) we use the exact
dimensions of restrictions at \emph{earlier} layers. For a space of nilpotents the
argument instead uses the equality conditions of the flag bound twice, first at \(K\) and
then at \(N\).

\subsection{A singular member with nonzero spectrum}\label{sec:3.1}

If \(C\in S\) has eventual rank in \([1,n-2]\), \eqref{eq:3} gives \(i(S)\le
n^2-2n+3=N-(n-3)\). This suffices unless \(n=3\) and \(i(S)=6\), a case considered below.
Suppose now that \(C\) has eventual rank \(p\). Write \(E=\mathbb C x\oplus F\) with
\(F=\im C=\ker l,\ Cx=0,\ lx=1\). The coefficient of \(t\) in \(\det(C+tD)\) is
\((lDx)\det(C|_F)\) in this decomposition, so \(Sx\subseteq F\). It is nonzero. By
\eqref{eq:4}, if \(V_N\ne M\) then \(V_N x\ne E\), whereas \(V_{N-1}|_F\) is full and
gives \(V_{N-1} Sx=E\). This proves \(i(S)\le N\).

If \(i(S)=N\), then \(V_{N-2}|_F\) cannot be full either. Otherwise \(V_{N-1}\supset
V_{N-2}C=MC\), and \(V_{N-1}x=V_{N-2} Sx=E\) since \(0\ne Sx\subseteq F\). Together these
imply \(V_{N-1}=M\) by evaluation at \(x\). The restriction lemma gives \(\dim
V_{N-1}|_F=N\), so the \(N-1\) increases from length zero, of initial dimension one, must
all equal one. In particular \(\dim S|_F=2\). For the transpose of \(C\) the stable image
is the annihilator of \(x\), naturally dual to \(E/\mathbb C x\). Thus the transpose gives
dimension two for the image of \(S\) under composition on the output with \(E\to E/\mathbb
C x\). Letters killing \(F\) inject into this latter image since their value on \(x\) lies
in \(F\). Their images are independent of the projected \(C\), which is invertible on
\(F\) after identifying the quotient with \(F\). Thus the kernel of \(S\to S|_F\) has
dimension at most one, so \(\dim S\le3\).

\subsection{The case of a simple zero eigenvalue}\label{sec:3.2}

Assume \(i(S)=N\) in the last case of \S\ref{sec:3.1}. Use block order \(F,\mathbb C x\) and choose
\[
  C=\begin{pmatrix}J&0\\0&0\end{pmatrix},\qquad
  D=\begin{pmatrix}H&y\\v&0\end{pmatrix}\in S,\qquad
  y\ne0,\quad v\ne0 .
\]
Here \(J\) is invertible. We can impose both nonvanishings because \(Sx\ne0,\ lS\ne0\),
and every bottom right entry is zero. By the restriction dimensions and their transpose
versions in \S\ref{sec:3.1}, the restrictions to the first block column of all letters lie in
the span of those of \(C,D\), and likewise for the first block rows. Also
\[
  \dim(V_j|_F)=j+1\qquad(0\le j\le N-1)
\]
by strict growth, deficiency at \(N-2\), and fullness at \(N-1\).

\proofstep{The compression must be scalar}
We first work at any such \(C\), with \(D\) as above. Write \(K_i=J^i HJ^{-1}J^{-i}\) for
\(i\in\mathbb Z\). Suppose \(K_0\) is nonscalar. The shared upper left block then
determines both pairs of coefficients in the restriction spans uniquely. Consequently
\(S=\langle C,D\rangle\).

Let \(b\) be the dimension spanned by the \(K_i\) modulo scalars. Any \(b\) consecutive
classes are independent. Indeed the first dependence of successive iterates makes their
span invariant under conjugation by \(J\), hence also under its inverse. We have \(1\le
b\le p^2-1\). For \(1\le j\le b+1\le p^2\le N-1\), the \(j+1\) restrictions from \(C^j,C^i
D C^{j-1-i}\) for \(0\le i<j\), multiplied on the right by \(J^{-j}\), are
\[
  \binom{I_F}{0},\quad\binom{K_0}{v J^{-1}},\quad
  \binom{K_i}{0}\quad(1\le i<j).
\]
The bottom row isolates the second map, and the consecutive classes give independence of
the rest. Thus they form a basis. Apply the bottom-row constraint to \(D C^i D\) with
\(j=i+2\) for \(0\le i<b\). This gives \(vJ^iH\in\mathbb C vJ^{i+1}\), equivalently \(v
K_i\in\mathbb C v\). The latter holds for all integer \(i\) by the choice of \(b\).

Each \(vJ^a\) is a simultaneous left eigenvector of all \(K_i\), since \(vJ^a
K_i=vK_{a+i}J^a\). These rows span \(F^*\). Indeed their span is invariant under \(J\) and
\(H=K_0J\), and adjoining \(l\) gives a nonzero row space invariant under \(C,D\). By
Cayley--Hamilton any \(p\) consecutive rows in the orbit are a basis. In the column basis
dual to \(v,\ldots,vJ^{p-1}\), every \(K_i\) is diagonal. Now the top block of the
normalized restriction of \(D^2\) satisfies
\[
  K_0K_1+y v J^{-2}\in\langle I_F,K_0,K_1\rangle .
\]
Conjugating this identity by all \(J^a\) shows that the rank-one matrices
\[
  (J^a y)(vJ^{-a-2})
\]
are diagonal in this same basis. Their two factors therefore occupy the same single
coordinate. Any \(p\) consecutive rows use distinct coordinates by independence, so this
bi-infinite sequence of coordinates has period \(p\) by comparing overlapping lists of
length \(p\). In particular \(J\) cycles the \(p\) lines of \(J^a y\), and \(v\), the row
at \(a=-2\), is supported only at the line with \(a\equiv p-2\pmod p\). Give degree
\(a\bmod p\) to \(J^a y\), and degree \(p-1\) to \(x\). Both letters advance degree by one
since \(H=K_0J\), \(Dx=y\) and the bottom row has the indicated support. This contradicts
fullness at any fixed length, as \(p\ge2\).

\proofstep{Varying the image}
We have proved for each letter \(C\) of eventual rank \(p\) and each \(D\) having both
off-diagonal blocks nonzero that \(H\) is proportional to \(J\). This is the
coordinate-free statement
\[
  C D C\in\mathbb C C^3.
\]
For each such \(C\), the conditions on \(D\) are generic by \S\ref{sec:3.1}, so the inclusion
holds for every \(D\) by linearity. Fix a pair as above and subtract a multiple of \(C\)
from \(D\) to arrange \(H=0\). The two restriction spans then put \(S\) inside \(\langle
C,y l,x v\rangle\), extending \(v\) by zero on \(x\). In particular \(Jy\) is independent
of \(y\). Otherwise \(\langle x,y\rangle\) would be a common proper invariant plane.

Set \(C_t=C+tD\). It has eventual rank \(p\) outside finitely many \(t\), since its
degree-\(p\) characteristic coefficient is nonzero at zero and the determinant vanishes
identically. Hence
\[
  C_t D C_t=\mu(t) C_t^3,\qquad \mu(0)=0 .
\]
Here \(\mu\) is rational and regular at zero by taking the quotient at any entry of
\(C^3\) that is nonzero. The coefficient on the left is \(D^2C+CD^2\), with \(D^2\) having
upper left block \(yv\). Since \(\mu(0)=0\), comparing the upper left blocks at order one
gives
\[
  J y v + y v J=\mu'(0)J^3 .
\]
The left side is nonzero, as its projection modulo \(\mathbb C y\) is \((Jy\bmod\mathbb C
y)v\). Its rank is at most two, forcing \(p=2\) and \(\mu'(0)\ne0\). Block elimination in
the singular matrix \(C+D\) gives \(vJ^{-1}y=0\). Multiplying the last identity on the
left and right by \(J^{-1}\) and taking traces now gives \(\mu'(0)\tr J=2vJ^{-1}y=0\).
Thus \(J^2\) is a nonzero scalar by Cayley--Hamilton and \(vJy=0\). All three of \(C,y l,x
v\) interchange the summands \(\mathbb C y,\langle Jy,x\rangle\), allowing zero images.
This again makes a full layer impossible. This proves \(i(S)\le N-1\) whenever an entirely
singular space has a letter of eventual rank \(p\).

\subsection{Size three with no letter of eventual rank two}\label{sec:3.3}

Suppose \(n=3\), there is a nonnilpotent letter, and each letter has eventual rank at most
one. A generic letter has rank two since a space of rank at most one would have a common
kernel hyperplane or a common image line by the same rank-one sum argument as in
\S\ref{sec:2.5}. It has nonzero trace by eventual rank at most one and the nonnilpotence
assumption. After scaling and similarity take \(C=E_{11}+E_{23}\) in one-based indices.
For \(D\in S\), the linear term in the determinant of \(C+tD\) gives \(D_{32}=0\). Choose
\(D\) with \(b=D_{12}\ne0,\ g=D_{31}\ne0\). Indeed vanishing identically of either entry
would give an invariant second coordinate line or the invariant plane of the first two
coordinates, respectively.

Now \(V_2 e_1=E\) by \(C^2,DC,CD\), since \(D e_1\) has third coordinate \(g\) and \(C D
e_1\) has second coordinate \(g\). Similarly \(e_1^* V_2=E^*\) using \(b\ne0\). Since
\(C^2=E_{11}\), the spaces \(V_2 C^2,C^2 V_2\) supply all first columns and first rows in
\(V_4\). In the remaining \(2\times2\) block the words
\[
  CDCD,\quad CDDC,\quad DCCD,\quad DCDC
\]
give independent matrices. Indeed \(CDCD\) has zero last row and entry \(gb\) at
\((2,2)\), and \(CDDC\) is supported there only at \((2,3)\), with value \(gb\). The last
rows of the two remaining blocks have entries \(gb\) at \((3,2)\) and \((3,3)\),
respectively, with \((3,2)\) zero for \(DCDC\). For example, \((D^2)_{32}=gb\) because
\(D_{32}=0\), and \(C\) sends the third coordinate vector to the second. These give the
asserted pivots by direct multiplication. Thus \(V_4=M\).

\subsection{Spaces of nilpotents}\label{sec:3.4}

Suppose now that all letters are nilpotent. A full cycle is impossible by \S\ref{sec:1}. Taking
a first letter of maximum rank, the last consequence of \S\ref{sec:1} rules out \(V_N\ne M\),
since another letter would have larger rank. Suppose now \(i(S)=N\). For any order there
must be a cycle of size \(p\). For \(n\ge4\) this follows from \eqref{eq:2} since
\(n^2-2n+3=N-(n-3)<N\). For \(n=3\), a cycle exists on any finite nonempty set of labels
and its length is at least two by nilpotence, so its size is exactly two. In every size
the remaining dimension gives a single transient label because a cycle of size one would
give a nonnilpotent letter. It follows that the maximum rank in \(S\) is \(p\). Indeed the
rescaling argument of \S\ref{sec:1} on just the \(p\) cyclic input dimensions gives a
polynomial restricted map with a nonzero \(p\)-rowed minor at zero, and hence at some
nonzero parameter. At such a parameter the column rescalings are invertible, giving rank
at least \(p\) for the original letter, and singularity gives the reverse bound.

Take a first letter \(B\) of rank \(p\), a single nilpotent Jordan block. Some cyclic
phase must choose a letter other than \(B\). Since \(\dim\ker B=1\), just one phase does,
its dimension is one, and the cycle has length \(p\). The other \(p-1\) phases choose
\(B\). The transient starts with \(B\), since the cyclic phase not choosing \(B\) already
spans \(\ker B\). The entry label \(\lambda\) from that transient has \(q_\lambda\le
p-1\). Otherwise the argument at the end of \S\ref{sec:1}, which uses only the one transient
and \(q_\lambda=\ell\), would give \(\rank B=1\). Thus every \(m_\mu\le p\) in
\eqref{eq:1}. The sum of restriction dimensions at length one on the cyclic phases is
exactly \(p+1\), since a value at least \(p+2\) would improve their common threshold to
\(N-p-1\) and \eqref{eq:1} would give \(i(S)\le N-1\). Therefore precisely one cyclic line
has a two-dimensional space of images under \(S\), all the others having one-dimensional
image spaces.

We describe the phases explicitly. Take \(e_p\) spanning \(\ker B\), and let \(A\) be the
letter chosen there. Then \(e_1=A e_p\) lies in \(\ker B^p=\im B\), with \(B^{p-1}e_1\) a
nonzero multiple of \(e_p\) by cyclic transport. Scale \(A\) so \(B^{p-1}e_1=e_p\). Set
\(e_j=B^{j-1}e_1\) for \(1\le j\le p\) and choose \(B e_0=e_1\). These form a basis, with
the cyclic lines from \(e_1,\ldots,e_p\). We locate the unique cyclic line with
two-dimensional image by differentiating just one trace. The coefficient of \(t\) in
\(\tr((B+tA)^p)\) is zero by nilpotence. Cyclicity of trace and our chain basis give
\[
  0=\tr(B^{p-1}A)=A_{0,p-1}+A_{1p}
  = A_{0,p-1}+1 .
\]
Thus \(w=Ae_{p-1}\) lies outside \(\im B\), and the exceptional line is \(\mathbb C
e_{p-1}\). Put \(R=S e_{p-1}=\langle e_p,w\rangle\).

The nilpotent identity on the single vector \(e_p\) now determines the action on the whole
plane \(R\). For all \(D\in S\) we have
\[
  \begin{aligned}
    D e_p &= a(D)e_1,\\
    D e_i &= b_i(D)e_{i+1} \qquad(1\le i\le p-2),\\
    D e_{p-1} &= c(D)w+d(D)e_p,
  \end{aligned}
\]
where the coefficients are linear forms. Here \(a(A)=c(A)=1\) and every \(b_i(B)=1\). For
a generic \(D\), following the first \(p-1\) steps from \(e_p\) and using \(D^{p+1}=0\)
gives
\[
  0=D^{p+1}e_p
  =a(D)\left(\prod_{i=1}^{p-2}b_i(D)\right)
  \big(c(D)D w+d(D)a(D)e_1\big).
\]
The product is one if the index set is empty. Since \(a,c\) and all the \(b_i\) are
simultaneously nonzero generically, \(D w\in\mathbb C e_1\) there and hence for every
\(D\) by linearity. Therefore all letters advance the direct summands
\[
  R,\ \mathbb C e_1,\ldots,\mathbb C e_{p-1}
\]
cyclically. They sum directly to \(E\) since \(w\notin\im B\). For each fixed length the
image of \(R\) lies in one summand. As \(p\ge2\), this contradicts normality and completes the proof of
Proposition~\ref{prop:singular}.

The restriction dimensions were essential here. Appendix~\ref{sec:plateau}
gives an example in which the unrestricted dimensions agree at two
consecutive lengths before fullness.

\section{Short commutators from a deficient layer}\label{sec:4}

Let \(n\ge3\) and suppose \(S\) contains an invertible letter. For now set \(k=i(S)-1\).
Write \(d_j=\dim V_j,\ d=d_1\ge2\). For each invertible \(C\in S\), \(V_j C\subseteq
V_{j+1}\) and equality propagates by multiplication on the left. Thus \(d_{j+1}>d_j\) for
\(0\le j\le k\), since a dimension plateau would contradict normality.
For a matrix \(C\) and a subspace \(H\) write
\[
  Z(C)=\{X\in M:CX=XC\},\qquad [C,H]=\{CX-XC:X\in H\}.
\]
Our aim is to bound the rank of the commutator on a short layer
by counting independent directions in \([C,M]\) over a much longer
interval of lengths.

\begin{proposition}[Short layers]\label{prop:short}
Put \(\gamma_n=\max(n,2n-4)\), \(e=K-i(S)\). Suppose that
\[
  i(S)>n^2-\gamma_n-d+1.
\]
For a generic \(C\in S\) and \(z=\dim Z(C)-n\), one has
\[
  z\le e+1,\qquad \dim[C,V_j]\le j+\max(0,e-z)
  \quad(j\ge1,\ 2j+2\le i(S)).
\]
Equality \(z=e+1\) forces \(V_{i(S)-1}\) to be the traceless hyperplane.
Whenever that layer is the traceless hyperplane under the same hypothesis,
\[
  \dim[C,V_r]+\dim[C,V_s]\le r+s+1+e-z
  \quad(r,s\ge1,\ r+s+2\le i(S)).
\]
In particular the hypothesis holds for \(i(S)\ge N\).
\end{proposition}

The proof has two parts. We first show that conjugation by invertible
letters moves every proper layer with a proper successor, except for
\(V_0\). We then count the growth this forces in the commutator space.
The second part applies at any chosen deficient length.
\subsection{Invariant layers}\label{sec:4.1}

Let \(S^\times\) be the invertible letters and \(\mathfrak g\) the linear span of
\begin{equation}\label{eq:10}
  P B C^{-1} P^{-1},\qquad C\in S^\times,\quad B\in S,
\end{equation}
where \(P\) ranges over products of invertible letters, including \(I\). It contains \(I\)
and is preserved with equality by each such conjugation, by inclusion and dimension.
Conjugation by \(P(C+tB)C^{-1}P^{-1}\) thus preserves it except at finitely many \(t\) for
which the letter is singular. Expanding the inverse formally at zero and taking the
coefficient of order one shows \([\mathfrak g,\mathfrak g]\subset\mathfrak g\). The
identical argument gives \([\mathfrak g,H]\subset H\) for every space \(H\) invariant by
all the letter conjugations.

\begin{lemma}[Variations of a product]\label{lem:tangent}
The space in \eqref{eq:10} satisfies \(\dim\mathfrak g\ge k+d\).
\end{lemma}

\begin{proof}
For \(s\ge1\) and \(C_1,\ldots,C_s\in S^\times\), put \(X=C_1\cdots C_s\) and
\[
  T(C_1,\ldots,C_s)=
  \sum_{a=1}^s C_1\cdots C_{a-1}\,S\,C_{a+1}\cdots C_s\subseteq V_s.
\]
Write \(r_s\) for the maximum dimension of this space over such tuples. Right
multiplication by \(X^{-1}\) takes the \(a\)-th summand to \(P S C_a^{-1}P^{-1}\) with
\(P=C_1\cdots C_{a-1}\). Thus \(r_s\le\dim\mathfrak g\), and \(r_1=d\).

Fix \(1\le s\le k\) and an invertible \(C\in S\). Since \(V_s C\subsetneq V_{s+1}\), some
product \(D_1\cdots D_s B\) with all letters in \(S\) lies outside \(V_s C\). Choose a
linear functional \(\phi\) killing \(V_s C\) and nonzero on this product. Then
\(\phi(C_1\cdots C_s B)\) is a nonzero polynomial on \(S^s\), as witnessed by the \(D_i\).
Its nonvanishing can be imposed simultaneously with invertibility of each \(C_i\) and
\(\dim T(C_1,\ldots,C_s)=r_s\), the latter by an \(r_s\)-row minor using a fixed basis of
\(S\) in each summand. For this choice,
\[
  T(C_1,\ldots,C_s,C)=T(C_1,\ldots,C_s)C+X S .
\]
The first summand has dimension \(r_s\) and lies in \(V_s C\), whereas \(XB\) lies outside
\(V_s C\). Hence \(r_{s+1}\ge r_s+1\). Summing these \(k\) inequalities gives
\(\dim\mathfrak g\ge r_{k+1}\ge d+k\), also for \(k=0\).
\end{proof}

We recall two elementary centralizer facts. For a matrix \(X\) the dimension of
\(Z(X)=\{Y:XY=YX\}\) is \(\sum_{\lambda,h} b_{\lambda,h}^2\), where \(b_{\lambda,h}\)
counts Jordan blocks of eigenvalue \(\lambda\) of size at least \(h\ge1\). Indeed
intertwiners between distinct eigenvalues vanish by generalized eigenspaces. Between
blocks of sizes \(s,t\) at the same eigenvalue the image of the cyclic generator may be
any vector killed by the \(s\)-th power of the target nilpotent part, giving \(\min(s,t)\)
parameters. Counting by levels proves the formula. The \(b_{\lambda,h}\) sum to \(n\).
Thus the dimension is \(n\) or at least \(n+2\), with equality to \(n\) precisely for one
block per eigenvalue. In that case \(Z(X)=\mathbb C[X]\) since the minimal polynomial has
degree \(n\). For nonscalar \(X\) no summand \(b_{\lambda,h}\) is \(n\), so the sum of
squares is at most \((n-1)^2+1\), by moving mass to the largest part.

\begin{lemma}[Codimension dichotomy]\label{lem:codim}
Either \(\mathfrak g=M\), or \(\operatorname{codim}\mathfrak g\ge\gamma_n=\max(n,2n-4)\).
\end{lemma}

\begin{proof}
Let \(H=\mathfrak g^\perp\) for the trace pairing and \(c=\dim H>0\). Each \(0\ne X\in H\)
is traceless and nonscalar since \(I\in\mathfrak g\). By cyclicity and closure under
brackets, \([X,\mathfrak g]\subseteq H\). Thus
\[
  2n-2\le\dim[X,M]\le \dim[X,\mathfrak g]+c\le2c.
\]
If \(c=n-1\), equality gives \(H=[X,\mathfrak g]\) for every nonzero \(X\in H\). In
particular \(\tr(X^2)=0\), since \(X=[X,Y]\) for some \(Y\in\mathfrak g\). Equality in the
centralizer bound requires block counts \(n-1,1\), so \(X=\lambda I+R\) with \(R\) of rank
one. Indeed the largest count is the dimension of an eigenspace. Since \(\tr R=-n\lambda\)
and \(\tr R^2=(\tr R)^2\), we have \(0=\tr X^2=n(n-1)\lambda^2\), hence \(X\) has rank
one.

If instead \(n\le c<2n-4\), then \(n\ge5\). A nonscalar \(X\) with no eigenspace of
dimension \(n-1\) has all block counts at most \(n-2\), so its centralizer dimension is at
most \((n-2)^2+4\) by moving mass up to this cap. This gives \(\dim[X,M]\ge4n-8>2c\). Thus
each \(X\in H\) is again \(\lambda(X)I+R(X)\) with \(\rank R(X)\le1\), using
\(\lambda(0)=0\). This decomposition is unique since the difference of two rank-one
matrices has rank at most two. It is linear, since the rank of \(R(X)+R(Y)-R(X+Y)\) is at
most three and a nonzero scalar matrix has rank \(n\).

In either case we have a nonzero linear space of matrices of rank at most one, \(H\)
itself or \(R(H)\), preserved by conjugation by all invertible letters. This follows from
preservation of \(H\) and uniqueness of the decomposition. Such a space has a common image
line or a common kernel hyperplane, since two rank-one elements with independent columns
and independent rows have rank-two sum. More explicitly, on fixing one nonzero element
every other element belongs to one of the two linear spaces sharing that image or killing
that kernel. A union of two proper subspaces cannot cover a vector space (add vectors
belonging exclusively to opposite subspaces). The common image or kernel is invariant by
all invertible letters, hence all letters, since every \(B\in S\) is a difference of
invertible letters \(B+tC,tC\) for \(t\) outside finitely many values. This contradicts
irreducibility.
\end{proof}

Combining Lemmas~\ref{lem:tangent} and~\ref{lem:codim}, unless \(i(S)\le
n^2-\gamma_n-d+1\), we have \(\mathfrak g=M\). In particular this holds whenever \(i(S)\ge
N\), since \(\gamma_n\ge n,\ d\ge2\). Assume \(\mathfrak g=M\) for the rest of the
estimate.

A proper subspace invariant under commutation with \(M\) and containing a nonscalar matrix
is exactly the traceless hyperplane. Indeed, commuting with a diagonal matrix with
pairwise distinct off-diagonal ordered differences (for instance entries \(2^i\), by
factoring powers of two) and interpolating in that commutator operator isolates any
nonzero off-diagonal entry. For a nonscalar diagonal matrix, commuting with a matrix unit
first gives such an entry. From one off-diagonal unit, commutation with its reverse gives
a diagonal difference, then commutation with arbitrary units gives all units connecting
either of those indices to another. Their commutators give every remaining off-diagonal
unit and diagonal difference.

If a layer is the traceless hyperplane its successor is full. An annihilator \(Y\) of the
successor would have \(Y S\subseteq\mathbb C I\). For \(Y\ne0\) and an invertible letter
\(C\), \(YC\) would be a nonzero scalar matrix, so \(Y\) would be invertible and \(\dim
YS=d\ge2\), impossible. Now every \(1\le j<k\) has \(\dim V_j\ge2\) and a proper
successor. If \(V_j\) were invariant under all invertible letter conjugations, then
\([\mathfrak g,V_j]\subseteq V_j\) would make it the traceless hyperplane, a
contradiction. Thus it fails invariance for some invertible \(C\), and hence for generic
\(C\), since \(CV_j C^{-1}\subseteq V_j\) is a polynomial condition after clearing the
determinant.

\subsection{Counting commutators and pairing complementary lengths}\label{sec:4.2}

For this subsection only, let \(k\) be \emph{any} integer with \(0\le k<i(S)\) and write
\(\epsilon=N-k\). The previous subsection applies under \(\mathfrak g=M\), and every layer
with \(1\le j<k\) fails invariance under some invertible letter because its successor is
still proper. If \(0\le k\le2\), the range \(j\ge1,\ 2j+1\le k\) is empty and the generic
letter is nonscalar since \(d\ge2\). The centralizer estimate gives \(z\le N-2n+2<N-k+1\).
Suppose \(k\ge3\). Choose \(C\) generic simultaneously for the noninvariance tests at all
\(1\le j<k\) and the ranks below. Set
\begin{equation}\label{eq:11}
  \begin{gathered}\theta X=CXC^{-1},\qquad L_j=V_j C^{-j},\qquad Z=Z(C),\\
  U=[C,M]=\im(\theta-I),\qquad
  f_j=\dim(L_j\cap U),\qquad q_j=\dim((\theta-I)L_j).\end{gathered}
\end{equation}
Right multiplication by any power of \(C\) preserves \(U,Z\) with equality, since
\([C,X]C^a=[C,XC^a]\) for all integers \(a\). Thus \(f_j=\dim(V_j\cap U)\). Also
\[
  (\theta-I)(X C^{-j})=[C,X]C^{-j-1},
  \qquad q_j=\dim[C,V_j]=\dim((V_j+Z)/Z).
\]
Here the last equality is rank and nullity with kernel \(V_j\cap Z\). The inclusion
\(V_jC+CV_j\subseteq V_{j+1}\) gives \(L_{j+1}\supseteq L_j+\theta L_j\) upon right
multiplication by \(C^{-j-1}\). Since \(\theta\) commutes with right multiplication by
\(C^{-j}\), we have \(\theta L_j\ne L_j\) exactly when \(\theta V_j\ne V_j\).
Noninvariance thus gives
\begin{equation}\label{eq:12}
  f_{j+1}\ge f_j+1\quad(1\le j<k),\qquad q_j\le f_{j+1}.
\end{equation}
Indeed \((\theta-I)L_j\subset L_{j+1}\cap U\), and for \(1\le j<k\) this image contains a
vector outside \(L_j\) by noninvariance. Such a vector is independent of \(L_j\cap U\). If
\(f_k=\dim U\) for generic \(C\), then \([C,M]\subset V_k\) generically, hence
\([S,M]\subset V_k\) by linearity. Here \([S,M]\) is the span of all \([D,X]=DX-XD\) for
\(D\in S,\ X\in M\). Its annihilator is the commutant of \(S\) by
\(\tr(Y[D,X])=\tr([Y,D]X)\). This commutant is scalar since words span \(M\). Thus
\([S,M]\) is exactly the traceless hyperplane, and \(V_k\) equals it by properness.
Conversely, if \(V_k\) is traceless and a hyperplane then \(U\subset V_k\), giving
\(f_k=m\) with \(m=\dim U\). All ranks in these tests can be taken generic by nonvanishing
minors, using \(\dim(V_k\cap U)=\dim V_k+\dim U-\dim(V_k+U)\).

Put \(z=\dim Z-n\ge0\), so \(m=\dim U=N-z\). For every \(k\) as above the first inequality
below holds. The second holds for every \(j\ge1\) with \(2j+1\le k\).
\begin{equation}\label{eq:13}
  z\le \epsilon+1,\qquad q_j\le j+\max(0,\epsilon-z).
\end{equation}
Indeed \(k-1\le f_k\le N-z\) gives the first inequality, with \(f_k=m\) if
\(z=\epsilon+1\). To see the second, first suppose \(f_k<m\). Then \eqref{eq:12} gives
\[
  q_j\le f_{j+1}\le m-1-(k-j-1)=j+\epsilon-z .
\]
If \(f_k=m\), \(V_k\) is the traceless hyperplane by the preceding argument. Cyclicity of
trace gives \(U^\perp=Z\), so \(M/Z\) pairs perfectly with \(U\). Because \(V_s
V_{k-s}=V_k\), the class of \(V_s\) in \(M/Z\) annihilates \(V_{k-s}\cap U\). For any
\(r,s\ge1\) with \(r+s+1\le k\) this gives
\[
  q_r\le f_{r+1},\qquad q_s\le m-f_{k-s},\qquad
  f_{k-s}-f_{r+1}\ge k-s-r-1 .
\]
The first and third inequalities use \eqref{eq:12}. In the second one we pair the original
spaces \(V_s,V_{k-s}\), whose relevant dimensions agree with those of the normalized
layers by \eqref{eq:11}. Adding gives
\[
  q_r+q_s\le r+s+1+\epsilon-z.
\]
At \(r=s=j\) we obtain \(2q_j\le 2j+1+\epsilon-z\). In this case \(\epsilon-z\ge-1\). For
\(\epsilon-z=-1,0\), integrality gives \(q_j\le j\). For \(\epsilon-z\ge1\) the right side
is at most \(2(j+\epsilon-z)\).

The two-length estimate applies whenever \(V_k\) is the traceless hyperplane, since then
\(f_k=m\). Taking \(k=i(S)-1\) gives \(\epsilon=e\) and \(2j+1\le k\) exactly when
\(2j+2\le i(S)\). Together with \S\ref{sec:4.1} this proves Proposition~\ref{prop:short}. For
any fixed \(j\) the rank of \(X\mapsto [C,X]\) on \(V_j\) is maximal at generic \(C\), so
the bound on \(q_j\) in \eqref{eq:13}, with the generic value of \(z\) on the right, holds
for all choices of the letter on the left.

\proofstep{Deficiency at length \(N\)}
Suppose \(V_N\ne M\). Then \(i(S)\ge N+1\), so \(\mathfrak g=M\) by \S\ref{sec:4.1} and we may
choose \(k=N,\ \epsilon=0\) in \eqref{eq:13}. We obtain \(z\le1\), hence \(z=0\) by the
parity of \(\sum b_{\lambda,h}(b_{\lambda,h}-1)\). A generic \(C\) is cyclic (one block
per eigenvalue) and
\begin{equation}\label{eq:13a}
  q_j\le j\qquad (1\le j,\ 2j+1\le N).
\end{equation}
In particular this holds up to \(j=p\) for all \(n\ge3\) and up to \(j=n\) for \(n\ge4\).
By maximality of generic rank, the inequality
\[
  \dim[X,V_j]\le j\quad(1\le j,\ 2j+1\le N)
\]
holds for \emph{every} \(X\in S\), including singular letters. This use of minors only
concerns the commutator map, which is polynomial without inverting \(X\).

\section{Spectral rigidity of the first layers}\label{sec:5}

Suppose \(n\ge3\) and \(V_N\ne M\). By Proposition~\ref{prop:singular},
\(S\) has an invertible letter. Apply \S\ref{sec:4.2} at \(k=N\).
In particular \eqref{eq:12} holds through \(j=N-1\), and \(f_N=N\) forces
\(V_N\) to be the traceless hyperplane.

\begin{proposition}[Short words at the maximum]\label{prop:rigidity}
Under these hypotheses \(S\) is a pencil and
\[
  \dim V_j=j+1\qquad (0\le j\le n-2).
\]
A generic letter \(C\) is invertible with simple spectrum. For any
fixed \(0\ne B\in S\) and generic \(C\), the \(j+1\) words of length
\(j\) in \(C,B\) with at most one occurrence of \(B\) are independent
for \(1\le j\le n\). The characteristic polynomial of a generic letter
has a nonzero coefficient strictly between its leading and constant terms.
\end{proposition}

There are two distinct issues here. Evaluation on one eigenvector
determines the small dimensions. To identify a basis of words in these
dimensions we must also control how conjugation acts on the quotient
by the centralizer.
\subsection{The generic letter and differentiation}\label{sec:5.1}

We perform the following spectral arguments over the algebraic closure \(\mathbb F\) of
\(\mathbb C(t_1,\ldots,t_d)\) with \(C=\sum t_i C_i\) for any basis \(C_1,\ldots,C_d\) of
\(S\). Extend all spaces by scalars. The ranks in \S\ref{sec:4} agree with generic ranks by
minors and clearing denominators. A polynomial identity with constant coefficients for
this letter holds on all of \(S\) since the \(t_i\) are algebraically independent.
Likewise all minors identically zero for complex choices remain zero for choices over
\(\mathbb F\). The dimensions of fixed word spans do not change, since they are ranks of
constant matrices whose columns are the flattened words. In particular fullness,
deficiency and irreducibility persist, and \eqref{eq:12}, \eqref{eq:13a}, and the
conclusion when \(f_N=N\) all apply here.

We will use derivatives in constant directions \(D=\sum d_i C_i\) with \(d_i\in\mathbb
C\). The derivation \(\partial_D=\sum d_i\partial_{t_i}\) extends uniquely to the
splitting field of the characteristic polynomial, and likewise to any finite algebraic
extension needed below. Indeed on adjoining an algebraic element \(\xi\) with monic
irreducible polynomial \(P\), set \(\partial_D\xi=-(\partial_D P)(\xi)/P'(\xi)\),
differentiating the coefficients in the numerator. The denominator is nonzero by
irreducibility and characteristic zero. The product rule on polynomials with this value
for the derivative of the variable kills every multiple of \(P\) upon evaluation at
\(\xi\), so it descends to the field. Repeat for finitely many roots. Thus every
differentiation below is an algebraic identity.

\subsection{Evaluation at an eigenline}\label{sec:5.2}

We first show
\begin{equation}\label{eq:14}
  q_j=j\quad(1\le j\le p),\qquad d_j=j+1\quad(0\le j\le n-2).
\end{equation}
For the generic \(C\), every eigenspace is a line by \S\ref{sec:4}. Write \(\Delta=\theta-I\)
on \(M\), with \(L_j,\theta\) as in \eqref{eq:11}. For any eigenvector \(v\ne0\) of
eigenvalue \(\lambda\), \(L_j v=V_j v\). These spaces are nested because \(C v=\lambda
v\), and grow strictly until full, since equality at any step propagates by multiplication
by \(S\). Thus \(\dim L_j v\ge j+1\) for \(0\le j\le n-1\). On the other hand
\[
  (\Delta L_j)v=(\lambda^{-1} C-I)L_j v,\qquad
  \dim(\Delta L_j)=\dim[C,V_j]\le j
  \quad(1\le j\le n-1).
\]
Here \(2(n-1)+1\le N\) allows \eqref{eq:13a}. The operator on the right of the first
equality loses exactly one dimension since \(v\in L_j v\) and the eigenspace is a line. It
follows that \(\dim(\Delta L_j)=j\) and evaluation on \(v\) is injective on \(\Delta
L_j\).

Take \(1\le j\le n-2\) and \(H\in L_j\) commuting with \(C\). Write \(Hv=\beta v\). For
every \(D\in S C^{-1}\), both \(D H\) and \(D\) belong to \(L_{j+1}\). For the first
assertion use \(C^{-1}H=H C^{-1}\), and for the second use the nesting. Therefore
\[
  \Delta(D H-\beta D)=(\Delta D)(H-\beta I)
\]
lies in \(\Delta L_{j+1}\) and kills \(v\). By injectivity it vanishes. If \(H-\beta
I\ne0\), its image is a nonzero \(C\)-invariant space and contains an eigenvector \(w\).
Then \((\Delta D)w=0\) for every \(D\in SC^{-1}\). Each \(D\) maps \(w\) into the same
one-dimensional \(C\)-eigenspace. The line of \(w\) is therefore invariant under \(S\), a
contradiction. Thus the kernel of \(\Delta|_{L_j}\) consists just of the scalars, proving
\eqref{eq:14} by rank and nullity, including the immediate case \(j=0\).

In particular \(S\) is a pencil. The evaluation just used also gives an injection
\begin{equation}\label{eq:15}
  (L_j+Z)/Z\longrightarrow E/\mathbb F v,\quad H+Z\longmapsto Hv+\mathbb F v
  \qquad(1\le j\le p).
\end{equation}
Indeed \(Zv=\mathbb F v\), and the source and image both have dimension \(j\).

We record a fact about repeated eigenvalues of a generic cyclic letter, also used in
\S\ref{sec:11}. If \(x\) is the first vector of a Jordan block of size at least two at
\(\lambda\), let \(l\) be its last coordinate row in Jordan form, with ones on the
superdiagonal. Then
\begin{equation}\label{eq:16}
  l x=0,\qquad l D x=0\quad(D\in S).
\end{equation}
For a constant direction \(D\), differentiating \(\chi(\lambda)=0\), where
\(\chi(z)=\det(zI-C)\), gives \((\partial_D\chi)(\lambda)=0\) since \(\chi'(\lambda)=0\).
By the cofactor formula this derivative is \(-\tr(\operatorname{adj}(\lambda I-C)D)\). The
adjugate is a nonzero multiple of \(x l\) by nullity one. The assertion extends to the
scalar extension of \(S\) by linearity.

\subsection{Words with one occurrence of a second letter}\label{sec:5.3}

Choose a constant \(B\in S\) independent of the generic \(C\). Put \(F=BC^{-1}\), and let
\(W\) be the subspace generated by the nonnegative iterates of \(F+Z\) under \(\theta\) on
\(M/Z\). Write \(b=\dim W\). The first \(b\) iterates are independent because a dependence
propagates. The first \(j\) iterates belong to \((L_j+Z)/Z\) by the words \(C^a B
C^{j-1-a}\), \(0\le a<j\). In particular \(b\ge1\) by \eqref{eq:14}.

Suppose \(b\le p\). Then \(W=(L_b+Z)/Z\) by \eqref{eq:14}, and \eqref{eq:15} is injective
on \(W\) for \emph{each} eigenvector \(v\). For any eigenvalue \(\rho\ne1\) of
\(\theta|_W\), lift a nonzero eigenclass to \(H\) with \(\theta H=\rho H\). Such a lift
exists since \(\theta-\rho I\) acts by \(1-\rho\) on \(Z\), allowing correction of any
representative. If \(Cv=\lambda v\), then \(Hv\ne0\) by \eqref{eq:15} and
\(CHv=\rho\lambda Hv\). Thus multiplication by \(\rho\) permutes the finite nonzero
spectrum. It also preserves the Jordan block sizes. Indeed
\[
  (C-\rho\lambda I)^s H=\rho^s H(C-\lambda I)^s.
\]
If the source block has size \(s\), applying the identity for powers \(s-1,s\) to its last
vector shows that the target has size at least \(s\), since \(H\) does not kill the first
vector. Follow each permutation cycle to get equality.

The group generated by these ratios acts transitively on the spectrum. To see this,
project \(W\) to a block from the generalized \(\lambda\)-space to the generalized
\(\nu\)-space for \(\nu\ne\lambda\). This projection is well defined since \(Z\) has zero
such block. It intertwines \(\theta\) with the block action, which has only eigenvalue
\(\nu/\lambda\) by triangularizing the two Jordan actions. Thus every such nonzero block
of \(B\), equivalently of \(F\), has ratio in the group. The sum over any orbit is
invariant under \(B,C\), giving transitivity. The single-eigenvalue case is included.

Consequently the spectrum consists of a scalar \(\lambda\) times the group of all \(m\)-th
roots of unity for some \(m\mid n\), with equal multiplicities. Indeed the action on any
one nonzero scalar is free, so the group has order equal to the orbit size \(m\), and
every member is an \(m\)-th root of unity. In particular \(\tr(C^N)=n\lambda^N\ne0\).

For every constant direction \(D\in S\), differentiate the power sums for \(1\le a\le n\).
All eigenvalues have common logarithmic derivative \(c_D=\partial_D\lambda/\lambda\), as
roots of unity are constants. Cyclicity of the trace gives
\[
  \tr(C^{a-1}D)=c_D\tr(C^a).
\]
Since \(Z=\mathbb F[C]\) is spanned by \(I,C,\ldots,C^{n-1}\), it follows that \(D-c_D
C\in Z^\perp=U\). Taking \(D=B\) gives \(0\ne B-c_B C\in S\cap U\), so \(f_1\ge1\).
Hence \eqref{eq:12} forces \(f_N=N\) and \(V_N\) traceless. This contradicts the preceding
power sum. We have proved \(b\ge n\). The same contradiction directly excludes a generic
characteristic polynomial with just leading and constant terms, since its roots would be a
scaled group of order \(n\).

The \(j\) independent classes and the pure power therefore give independent matrices
\begin{equation}\label{eq:17}
  C^j,\quad C^i B C^{j-1-i}\quad(0\le i<j)
  \qquad(1\le j\le n).
\end{equation}
For \(1\le j\le p\), the classes of these mixed words after right multiplication by
\(C^{-j}\) span \((L_j+Z)/Z\) by \eqref{eq:14}. Thus for any eigenvector \(x\),
\begin{equation}\label{eq:18}
  V_jx=\Span(x,Bx,CBx,\ldots,C^{j-1}Bx).
\end{equation}
Indeed \(Zx=\mathbb F x\), and all displayed vectors occur up to nonzero scalars. At
\(j=p\) the left side is \(E\). A repeated eigenvalue is impossible by \eqref{eq:16} and
\(lC=\lambda l\). In the resulting eigenbasis every off-diagonal entry of \(B\) is
nonzero, since a missing entry would exclude that coordinate in \eqref{eq:18} for its
input eigenvector. The independence in \eqref{eq:17} holds for a generic \emph{complex}
choice of \(C\) by minors, for any fixed nonzero \(B\in S\) since changing the independent
second letter just rescales the projected classes.
This proves Proposition~\ref{prop:rigidity}. To see explicitly that the
spectral conclusions specialize to complex letters, use nonvanishing of
the discriminant for simplicity and of any one nonzero intermediate
coefficient for the last assertion.

We also record a trace identity used below. For \(D\in M\), let
\(Q(z)=\det(I-zD)=\sum_{j=0}^n c_j(D) z^j\), where \(c_0=1\). Factoring over eigenvalues
and expanding each geometric series gives
\[
  -zQ'(z)=Q(z)\sum_{j\ge1}\tr(D^j) z^j.
\]
Thus vanishing of the first \(h\) traces is equivalent to vanishing of the first \(h\)
coefficients after the constant one for \(1\le h\le n\), by successively comparing powers
and dividing by \(1,\ldots,h\).

\section{A singular letter with nonzero spectrum}\label{sec:6}

We return to complex scalars. Under \(n\ge3\) and \(V_N\ne M\),
Proposition~\ref{prop:rigidity} gives \(\dim S=2\). The next step
uses the fact that a singular letter with a nonzero eigenvalue
restricts both sides of the last deficient layer.

\begin{proposition}[A simple zero eigenvalue forces rank one]\label{prop:nonzero}
If \(n\ge3\), \(S\) is normal, \(V_N\ne M\), and a singular
letter has a nonzero eigenvalue, then \(S\) contains a rank-one letter.
In this case \(S\) is similar to \(P_{\mathrm{II}}\).
\end{proposition}

Every such letter has eventual rank \(p\) by \eqref{eq:3}. Fix one, called \(C\), and write
\[
  E=\mathbb C x\oplus F,\qquad Cx=0,\qquad F=\im C=\ker l,\qquad lx=1.
\]
Here \(C\) acts invertibly on \(F\) and \(lC=0\). By \eqref{eq:4} and transposition
\(V_N\) contains both \(M C\) and \(C M\). Their sum is the hyperplane defined by \(l X
x=0\), as is seen in this decomposition. Therefore
\begin{equation}\label{eq:19}
  V_N=\{X:l X x=0\}.
\end{equation}
In particular every other singular member with nonzero spectrum has the very same right
and left kernel lines, by uniqueness of the rank-one tensor defining this hyperplane.

Let \(U_j=V_j|_F\). The restriction lemma with the single phase \(F\) gives strict
increase until fullness at or before \(N-1\). In fact
\begin{equation}\label{eq:20}
  \dim U_j=j+1\quad(0\le j\le N-1).
\end{equation}
To prove this, if \(Sx\) meets \(F\) nontrivially, \(V_{N-1} Sx=E\), contradicting
\eqref{eq:19}. Thus \(Sx\) is a line complementary to \(F\), and it is different from
\(\mathbb C x\) by irreducibility. Choose \(D\in S\) with \(l D x=1\) and put
\[
  z=Dx=x+u,\qquad w=lD=l+v,\qquad 0\ne u\in F,\quad vx=0.
\]
By transposition \(l S=\mathbb C w\), with \(v\ne0\). Now \(C z=Cu\ne0\) belongs to
\(V_2x\cap F\). Hence \(U_{N-2}\) is deficient by \eqref{eq:19}, proving \eqref{eq:20}.
The identical argument gives \eqref{eq:20} for transposes with input hyperplane the rows
killing \(x\).

\subsection{Evaluation at the kernel line}\label{sec:6.1}

Write \(P_j=V_j x\) and \(Q_j=l V_j\). For \(0\le j\le p\), the space \(U_{N-j-2}\) has
codimension \(j+1\). Its annihilator in \(E^*\otimes F\), pairing \(r\otimes y\) with
\(X\) by \(r X y\), contains
\begin{equation}\label{eq:21}
  Q_i\otimes C^{j+1-i}u\quad(0\le i\le j),\qquad
  l\otimes (P_{j+2}\cap F).
\end{equation}
The same inclusions hold whenever \(0\le j\le N-2\). Indeed the lengths of the three
product segments are \(i,N-j-2,j+2-i\), and this follows by \eqref{eq:19} since
\(C^{s}u=C^{s}Dx\) for \(s\ge1\). Returning to \(0\le j\le p\), the cumulative row orbit
through \(j\) has dimension at least \(j+1\). Select independent rows from the \(Q_i\),
including \(l\), spanning this cumulative orbit. The corresponding tensors in
\eqref{eq:21} are independent since their first factors are independent and the second
factors nonzero. Thus these tensors form a basis, and the only ones in their span with
first factor \(l\) lie on the line of \(l\otimes C^{j+1}u\). This proves
\begin{equation}\label{eq:22}
  P_{j+2}\cap F=\mathbb C C^{j+1}u\qquad (0\le j\le p).
\end{equation}
In particular, \(C P_i\subset P_{i+1}\cap F\) gives
\[
  P_i\subset \Span(x,C^{i-1}u)\qquad(1\le i\le p+1).
\]
Applying \eqref{eq:reach} to the line of \(x\) shows that \(u,Cu,\ldots,C^{p-1}u\) are a basis of
\(F\). If \(2\le i<p\) and \(P_i\) has dimension two, then \(x\in P_i\), hence \(z\in
P_{i+1}\), which would force \(C^i u\) proportional to \(u\). For \(i=p,p+1\), having
\(x\in P_i\) implies \(x\in P_N\) by iteration since \(i\mid N\), contrary to
\eqref{eq:19}. In view of \eqref{eq:22} this proves, also on the dual side,
\begin{equation}\label{eq:23}
  P_i=\mathbb C C^{i-1}u,\qquad Q_i=\mathbb C v C^{i-1}
  \qquad(2\le i\le p+1).
\end{equation}
In particular \(v,vC,\ldots,vC^{p-1}\) are a basis of \(F^*\) on restriction. As \(D z\in
P_2\) and \(D C^j u\in P_{j+2}\), we get
\[
  v u=-1,\qquad v C^j u=0\ (1\le j\le p-1).
\]
Write \(C^p u=\sum_{j=0}^{p-1} t_j C^j u\) with \(t_0\ne0\). Then \(v C^p u=-t_0\). By
\eqref{eq:23} there are scalars with
\[
  Dz=a_0 C u,\qquad D C^j u=a_j C^{j+1}u\quad(1\le j\le p-1).
\]

\subsection{The companion relation}\label{sec:6.2}

First suppose \(C^p u=t_0 u\). We have \(D u=a_0 C u-z\) and \(C u\) is itself available
from \(u\) in one step. Thus \(z\in S u\), while \(u\in V_p z\) and \(u\in V_p u\).
Starting at \(x\) we reach \(u\) in \(p+1\) steps, may repeat a return of length \(p\)
once and returns of length \(p+1\) exactly \(p-2\) times, and then reach \(z\) in one
step. The total is \(N\), contradicting \eqref{eq:19}.

Thus \(C^p u\) is not proportional to \(u\). We claim \eqref{eq:22} at one more step,
\(j=p+1\). Here \(N-p-3=p^2-3\ge1\). The codimension in \eqref{eq:20} is now \(p+2\).
Modulo \(\mathbb C l\otimes F\), the tensors of \eqref{eq:21} for \(1\le i\le p+1\) become
\[
  v C^s\otimes C^{p+1-s}u\qquad(0\le s\le p)
\]
with the first factors restricted to \(F\). They are independent. Indeed the first \(p\)
first factors are a basis, and the last is a linear combination with coefficient
\(t_0\ne0\) on \(v\) by the companion relation on \(F\). In any dependence the component
on \(v\) would therefore require the two independent vectors \(C^{p+1}u,Cu\) to cancel.
The first and last coefficients vanish, then all the rest vanish. This leaves only one
dimension in the annihilator for tensors in \(\mathbb C l\otimes F\), proving the claim.
It follows that \(C P_{p+2}\subset\mathbb C C^{p+2}u\), so the projection of \(D C^p u\)
to \(F\) along \(x\) equals \(r C^{p+1}u\) for some scalar \(r\).

Compute this projection using \(D u=a_0 C u-z\), then replace \(t_0 u\) by \(C^p
u-\sum_{j=1}^{p-1}t_j C^j u\). In the basis \(C u,\ldots,C^p u\) the identity is
\[
  t_0 a_0 C u-C^p u+\sum_{j=1}^{p-1} t_j C^j u
  +\sum_{j=1}^{p-1}t_j a_j C^{j+1}u
  = r\sum_{j=0}^{p-1} t_j C^{j+1}u .
\]
In particular \(-1=(r-a_{p-1})t_{p-1}\). Thus \(\tr C=t_{p-1}\ne0\) by the companion basis.

Each \(D-a_j C\), \(1\le j\le p-1\), is singular with a kernel vector in \(F\), hence
nilpotent by the uniqueness following \eqref{eq:19}. Likewise \(D-a_0 C\) kills \(z\)
since \(Cz=Cu\), and is nilpotent because \(z\notin\mathbb C x\). Taking traces shows all
\(a_j\) equal a common \(a\). Now \(D-aC\) sends \(x\) to \(z\), kills \(z\) and kills
\(Cu,\ldots,C^{p-1}u\). These \(n\) inputs form a basis since \(z=x+u\), so \(D-aC\) has
rank one. Proposition~\ref{prop:rankone} now applies. Type I cannot have a singular member
with nonzero spectrum, since in its pencil \(\det(I-z(A+tB))=1-t(z^p+\beta z^n)\) and both
singular directions are nilpotent. Type II has such a member by \S\ref{sec:2.4}, since removing
the top coefficient leaves a polynomial of degree \(p\). The parameter normalization is
given in \S\ref{sec:10.1}.

It remains to exclude a normal pencil satisfying all four conditions
\begin{equation}\label{eq:rem}
  \begin{gathered}
  n\ge3,\qquad V_N\ne M,\qquad S\ \text{contains no rank-one letter},\\
  \text{every singular member of }S\text{ is nilpotent}.
  \end{gathered}
\end{equation}

\section{Singular directions and a square-zero generator}\label{sec:7}

Assume \eqref{eq:rem} throughout \S\ref{sec:7}--\S\ref{sec:9}. The determinant on the pencil is a
nonzero homogeneous binary form of degree \(n\), since \S\ref{sec:3} gives an invertible
letter. Its projective roots are precisely the one-dimensional spaces of singular letters.
Each such line is spanned by a nilpotent matrix.

\subsection{Complementary images}\label{sec:7.1}

\begin{lemma}[Complementary images]\label{lem:complement}
Let \(0\ne J\in S\) be singular. Then for any \(L\in S\)
independent of \(J\), one has \(E=\im J\oplus L\ker J\).
The multiplicity of the singular direction of \(J\) in the determinant
of the pencil is its corank.
\end{lemma}

\begin{proof}
Fix any nonzero singular \(J\) and invertible \(C\) in \(S\). Use the order \(J,C\) in
\S\ref{sec:1}. In the full-cycle case the selected images give \(E=\im J\oplus C\ker J\),
because \(J\) kills the phases choosing \(C\) and is injective on the sum of the others.

In the exceptional case of \S\ref{sec:1}, the periodic application sequence from the entry
label is \(C^{\ell-1}J\). Let \(F=F_\lambda=\im J\). The cyclic complements are
\(F,CF,\ldots,C^{\ell-1}F\), and the transient line is \(\mathbb C x\) of largest label
\(\mu\). Since the label immediately below \(\mu\) is \(\lambda\), the space \(D_\lambda\)
is \(F\oplus\mathbb C x\). Thus \(C x=v+c x\), \(v\in F\), and
\[
  \ker J=F\oplus\cdots\oplus C^{\ell-2}F\oplus\mathbb C x .
\]
If \(c=0\), the single letter \(C\) takes the transient line injectively into the cyclic
complement. For that last label the prefix length can be reduced to one. All cyclic labels
already have prefix length at most \(\ell\). The restriction argument then gives fullness
by \(np-\ell+\ell=N\), a contradiction. Hence \(c\ne0\), proving the same direct sum as
above.

For \(D\in S\) and an eigenvalue \(t\) of \(DC^{-1}\), apply this direct sum to
\(J=D-tC\), unless \(J=0\). It states precisely that the image and kernel of
\(DC^{-1}-tI\) are complementary. This proves diagonalizability of each \(DC^{-1}\), since
all Jordan blocks at each eigenvalue have size one.

Consequently, for any \(L\) independent of \(J\),
\begin{equation}\label{eq:24}
  E=\im J\oplus L\ker J,
\end{equation}
by writing \(C\) in the basis \(J,L\). In particular \(\det(J+tL)\) has order \(\dim\ker
J\) at zero. Divide each column corresponding to a basis vector of \(\ker J\) by \(t\),
and use \eqref{eq:24} to see that the resulting determinant is nonzero at zero. Hence the
sum of the coranks over the distinct singular directions is \(n\). No representative of a
projective point is zero, so every corank is less than \(n\). There are at least two
directions. When there are just two, the ranks of their generators sum to \(n\) and their
images sum directly to \(E\) by \(SE=E\).
\end{proof}

If \(n=3\), every nonzero singular letter has rank two because a rank-one letter was
excluded. There are three singular directions, each of multiplicity one. The first two
coefficients after the leading term of the characteristic polynomial vanish on all three
by nilpotence. They vanish identically because they have degrees one and two. This
contradicts the exclusion of a generic polynomial with just leading and constant terms in
\S\ref{sec:5.3}. We may suppose \(n\ge4\).

\subsection{The quadratic relation}\label{sec:7.2}

By \eqref{eq:14}, \(d_2=3\). A nonzero quadratic relation can be written
\[
  a X Y+b Y X+c X^2=0
\]
in some basis \(X,Y\) of the pencil. Indeed its quadratic form on the two-dimensional dual
has a nonzero isotropic vector over \(\mathbb C\), which can be made the coordinate
functional picking \(Y\). If at least one of \(a,b\) is nonzero and the other vanishes, a
product of two independent letters is zero. Its right factor has nonzero proper image
invariant under both factors, impossible. If \(ab\ne0\), solving for \(YX\) makes \(\im
X\) invariant, so \(X\) is invertible. Then conjugation by \(X\) preserves the pencil. The
normalized powers \(V_j X^{-j}\) are products of conjugates of \(S X^{-1}\) by powers of
\(X\), hence are all contained in the commutative algebra generated by \(Y X^{-1}\). This
contradicts fullness since \(M\) is noncommutative. Thus the relation must be \(T^2=0\)
for some nonzero \(T\in S\).

Put \(R=\im T,\ r=\dim R\), so \(2\le r\le n/2\). We divide the proof according to the
number of projective roots. In both cases \(T\) is one of their representatives.

\section{Excluding three or more singular directions}\label{sec:8}

Suppose there are at least three singular directions. For \(n\ge5\)
we will construct a nilpotent generator \(A\) independent of \(T\) and
compare the images of \(A^iT\) with the kernels of the first two powers
of a third singular generator.

\proofstep{Size four}
Suppose \(n=4\). The first two characteristic coefficients after the leading one vanish
identically, by their degrees. Choose an invertible \(C\in S\). Since \(T^2=0\),
\[
  \tr((C+tT)^3)=\tr(C^3)+3t\tr(C^2T).
\]
There are at least two finite singular parameters, so this affine polynomial vanishes
identically. By the trace identity of \S\ref{sec:5.3} and homogeneity, the third coefficient
vanishes identically as well. This again contradicts \S\ref{sec:5.3}. We may assume \(n\ge5\).

\subsection{The first return to the image of the square-zero letter}\label{sec:8.1}

Choose an invertible complex \(C\) satisfying \eqref{eq:17} with \(B=T\). Let \(\delta-1\)
be the least \(i\ge0\) with \(TC^i|_R\ne0\). Such an index exists because the span of the
\(C^iR\) is nonzero and invariant under \(C,T\), hence all of \(E\). Then \(\delta\ge2\)
and
\begin{equation}\label{eq:25}
  \begin{gathered} TC^i T=0\quad(0\le i<\delta-1),\qquad M_0=TC^{\delta-1}T\ne0,\\
  R,CR,\ldots,C^{\delta-1}R\ \text{are in direct sum}.\end{gathered}
\end{equation}
Indeed \(TC^{-1}\) is injective on \(R\) by \eqref{eq:24}, and kills \(C^i R\) for \(1\le
i\le\delta-1\). Apply it to a dependence to isolate the first term, then apply \(C^{-1}\)
to the remaining dependence and repeat. The row version, namely directness of the sum of
\(\row(T) C^i\) for \(0\le i<\delta\), follows by transposition with the same shortest
return. We have \(\delta r\le n\). Replacing \(C\) by \(C+tT\) preserves the vanishing
products and \(M_0\) by expansion.

As \(r\ge2\) and \(n\ge5\), we have \(\delta+1\le n-2\) and \(\delta+2\le n\). Thus
\eqref{eq:14} and \eqref{eq:17} give a unique expansion
\begin{equation}\label{eq:26}
  M_0=\alpha C^{\delta+1}
  +\sum_{i=0}^\delta \beta_i C^i T C^{\delta-i}.
\end{equation}
We prove \(\alpha\ne0\). Otherwise projection modulo \(R\) and \eqref{eq:25} force
\(\beta_\delta\ne0\). Indeed if it were zero, all \(\beta_i\) with \(1\le i<\delta\) would
vanish by invertibility of \(C\), and \(M_0=\beta_0 T C^\delta\) is impossible. For the
last assertion use the following row-space argument. If \(M_0=\beta_0 T C^\delta\), its
row space is that of \(T\) by rank and containment, hence \(\row(T) C^\delta=\row(T)\).
The sum of \(\row(T) C^i\), \(0\le i<\delta\), is then invariant under right
multiplication by \(C,T\), hence is the entire dual. It is direct by transposed
\eqref{eq:25}. Under \(C\) its summands advance cyclically, and under \(T\) they are
killed except possibly the last, which maps into the first. Such a cyclic decomposition
with \(\delta\ge2\) precludes normality.

Now \(\beta_\delta\ne0\) in the proposed case \(\alpha=0\) gives \(C^\delta
R\subset\bigoplus_{i<\delta} C^i R\). Write \(C^\delta|_R=\sum_{i<\delta} C^i D_i\) with
\(D_i:R\to R\). Projection of \eqref{eq:26} onto \(C^iR\) for \(1\le i<\delta\) gives
\[
  \beta_i T C^{\delta-i}+\beta_\delta D_i T=0 .
\]
Evaluation on \(C^{i-1}R\) gives \(\beta_i=0\) by \eqref{eq:25}, since \(TC^{i-1}|_R=0\)
while \(TC^{\delta-1}|_R\ne0\), hence \(D_i=0\). Thus \(C^\delta R=R\), and the column
version of the same cyclic decomposition is impossible. This proves \(\alpha\ne0\).

By replacing \(C\) with \(C+tT\) generically we may require \(\beta_0\beta_\delta\ne0\).
Indeed in the substituted identity \(C=(C+tT)-tT\), terms with two \(T\)'s at length
\(\delta+1\) can only contribute \(M_0\). The coefficients of the terms with one
occurrence of \(T\) become \(\beta_i-t\alpha\) before division by the new coefficient of
\(M_0\), which equals 1 at \(t=0\). Invertibility and the required independence persist
away from finitely many values of \(t\) by the minors nonzero at zero.

Multiplying \eqref{eq:26} separately on the left and on the right by
\(T\), and using \(TM_0=M_0T=0\), gives
\[
  \begin{aligned}
  0&=\alpha T C^{\delta+1}+\beta_{\delta-1}M_0 C+\beta_\delta T C^\delta T,\\
  0&=\alpha C^{\delta+1}T+\beta_1 C M_0+\beta_0 T C^\delta T .
  \end{aligned}
\]
Multiply the first by \(\beta_0\), the second by \(\beta_\delta\), subtract and substitute
\eqref{eq:26}. The coefficient of \(C^{\delta+2}\) in the resulting relation is
\(\alpha(\beta_0\beta_{\delta-1}-\beta_\delta\beta_1)\).
By \eqref{eq:17} at \(\delta+2\) it is zero, so we can write
\(h=\beta_0\beta_{\delta-1}=\beta_\delta\beta_1\).
The coefficient of \(T C^{\delta+1}\) gives \(\beta_0(\alpha+h)=0\), so \(h=-\alpha\ne0\).
The interior coefficients of the terms with one \(T\) now give
\(h(\beta_i-\beta_{i-1})=0\) for \(1\le i\le\delta\). All \(\beta_i\) equal a common
\(\beta\ne0\) and \(\alpha=-\beta^2\). Expanding powers and using \eqref{eq:25} and
\eqref{eq:26} proves that the new basis \(A=C-\beta^{-1}T,T\) satisfies
\begin{equation}\label{eq:27}
  \begin{gathered} A^{\delta+1}=0,\qquad A^\delta\ne0,\\
  TA^iT=0\ (0\le i<\delta-1),\quad TA^{\delta-1}T=M_0\ne0 .\end{gathered}
\end{equation}
For clarity, in the expansion of \(A^{\delta+1}\) the only nonzero term with two \(T\)'s
is \(\beta^{-2}M_0\), which cancels the pure and one-\(T\) terms by \eqref{eq:26}. The
nonzero power follows from \eqref{eq:17} at \(\delta\).

\subsection{Restrictions to the kernel of a nilpotent letter}\label{sec:8.2}

\begin{lemma}[Restriction at a nilpotent kernel]\label{lem:kernel}
Let \(J\) be any nonzero nilpotent letter of index \(h\) and \(L\) independent of \(J\).
There exists \(x\in\ker J\) with
\begin{equation}\label{eq:28}
  V_{h-1}x\subseteq\ker J^2,\qquad J^{h-1}L x\ne0.
\end{equation}
\end{lemma}
\begin{proof}
Apply \(J^{h-1}\) to the direct sum in Lemma~\ref{lem:complement}.
As \(J^h=0\), this gives \(J^{h-1}L\ker J=\im J^{h-1}\ne0\).
Fix \(x\in\ker J\) giving a nonzero value.

Suppose first \(2\le h<n\). For any invertible \(C\in S\) we have
\begin{equation}\label{eq:29}
  V_{h-1}=\Span
  \{C^{h-1-i}J^i:0\le i<h\}.
\end{equation}
For \(1\le i<h\), left multiplication by \(J\) induces a map
\[
  V_{i-1}/(V_{i-2}C)\ \longrightarrow\ V_i/(V_{i-1}C)
\]
with \(V_{-1}=0\). Both spaces are lines by \eqref{eq:14}. A zero map would give \(J
V_{i-1}\subset V_{i-1}C\), so \(X\mapsto J X C^{-1}\) would act on the \(i\)-dimensional
space \(V_{i-1}\). This operator is nilpotent, but its \((h-1)\)-st power on \(C^{i-1}\)
is \(J^{h-1}C^{i-h}\ne0\). This is impossible for \(i<h\). Composing the nonzero maps
gives \(J^i\notin V_{i-1}C\) for \(1\le i<h\). Transposing the argument gives \(J^i\notin
C V_{i-1}\) as well, since the transposed spaces have the same dimensions. Now \(V_i=C
V_{i-1}\oplus\mathbb C J^i\), yielding \eqref{eq:29}.

Consequently \(V_{h-1}x\) is the line of \(C^{h-1}x\). It contains \(J^{h-2}Lx\ne0\),
which is killed by \(J^2\). This proves \eqref{eq:28}.

For \(h=n\), the kernel of \(J\) is the line of \(x\). The matrices
\[
  T_i=J^i L J^{p-i}\qquad(0\le i\le p)
\]
are independent. In fact \(J^p L J^p\ne0\) by the choice of \(x\), and multiplying on the
left by \(J^{p-i}\) and on the right by \(J^i\) isolates the \(i\)-th term of any
dependence. The \(p\) consecutive differences are independent elements of \([J,V_p]\),
obtained by commuting \(J\) with \(J^i L J^{p-1-i}\). They span it by \eqref{eq:13a}
applied to \(J\) using maximality of generic rank. Only \(T_p\) can be nonzero on \(x\),
and it sends \(x\) into \(\ker J\). Thus \(JYx=[J,Y]x\in\ker J\) for all \(Y\in V_p\),
proving \eqref{eq:28} in this case too.
\end{proof}

\subsection{Comparing the two kernels}\label{sec:8.3}

The basis \(A,T\) from \eqref{eq:27} consists of singular letters. A third singular line
has a representative \(J=A+tT\) with \(t\ne0\). It is nilpotent. We will prove
\begin{equation}\label{eq:30}
  \im(A^i T)\cap\ker J^2
  \ \subseteq\ \ker J\qquad (0\le i\le\delta).
\end{equation}
We have \(\ker A\cap\ker T=0\) by normality, \(R\subseteq\ker T\) by \(T^2=0\), and
\(R\cap AR=0\) by \eqref{eq:24} with \(J\) there equal to \(T\). Let \(y\in\im(A^i T)\)
with \(J^2y=0\).

\begin{itemize}
\item If \(i\le\delta-2\), \eqref{eq:27} gives \(Ty=0\) and hence \(A^2y+tTAy=0\). For
\(i<\delta-2\) we have \(TAy=0\) directly. For \(i=\delta-2\) we have \(A^2y\in\ker A\) by
\(A^{\delta+1}=0\), while \(TAy\in\ker T\). In both cases the two terms vanish and
\(Ay\in\ker A\cap\ker T=0\).
\item If \(i=\delta-1\), then \(A^2y=0\), so \(ATy+TAy=0\). The terms belong to \(AR,R\)
respectively and both vanish. Hence \(Ty\) and \(Ay\) lie in \(\ker A\cap\ker T\).
\item If \(i=\delta\), then \(Ay=0\) and \(ATy=0\). Again \(Ty=0\).
\end{itemize}

This proves \eqref{eq:30}. Now apply Lemma~\ref{lem:kernel} with \(L=T\). Every monomial
of \(J^{h-2}T\) expanded in \(A,T\) ends on the right in \(T\). Reading from the left
through the first \(T\), it begins with \(A^i T\), \(i\le\delta\), or it is zero by
\eqref{eq:27}. Each monomial sends \(x\) into \(\ker J^2\) by \eqref{eq:28}, hence into
\(\ker J\) by \eqref{eq:30}. Summing gives \(J^{h-1}T x=0\), contradicting \eqref{eq:28}.
This excludes three or more singular directions.

\section{Two singular directions}\label{sec:9}

Write \(S=\langle A,B\rangle\) with \(A,B\) on the two singular
lines. Both are nilpotent. By \S\ref{sec:7.1} their ranks sum to \(n\), their
images are complementary and both ranks are at least two. The two
orders \(A,B\) and \(B,A\) are governed by Lemma~\ref{lem:exception}.
If one order has a transient label, the other supplies a rank-one
\emph{word}. We exploit its scalar returns. If both orders have full
cycles, we compare the numbers of occurrences of short strings.
Neither argument requires the quadratic relation of \S\ref{sec:7.2}.

\subsection{A transient label and a scalar recurrence}\label{sec:9.1}

Suppose one order has a transient label. Within this subsection let the first letter be
\(J\), the second \(L\), and set \(r=\rank J,\ F=\im J\). By \S\ref{sec:1} we have \(n=\ell
r+1,\ \ell\ge2,\ r\ge2\), and the cyclic phases are \(F,LF,\ldots,L^{\ell-1}F\), with
\[
  JL^i F=0\quad(0\le i<\ell-1),\qquad JL^{\ell-1} F=F .
\]
The reverse order has a full cycle, since \(\rank L=n-r>p/2\). Its circular word repeated
to length \(n\) has \(r\) occurrences of \(J\) since the rank of the first letter \(L\)
counts its occurrences. Consecutive \(J\)'s have spacing at least \(\ell\) by the
displayed vanishing. Thus one spacing is \(\ell+1\) and all others are \(\ell\). By the
prefix count of \S\ref{sec:1.4} for powers of the \emph{first} letter \(L\),
\[
  \rank L^\ell=1,\qquad L^{\ell+1}=0 .
\]
Write \(L^\ell=z w\) with \(z,w\ne0\). Iterate \(E=F+\im L\) until \(L^{\ell+1}=0\). The
first \(\ell\) transported spaces have dimension \(r\) each and the final one has
dimension at most one. Since \(\ell r+1=n\), the sum is direct and the last space is the
line of \(z\). Thus
\[
  E=W\oplus\mathbb C z,\qquad W=\bigoplus_{i=0}^{\ell-1}L^i F .
\]
In particular \(L^\ell F=\mathbb C z\). The operators on \(F\)
\[
  R=JL^{\ell-1}|_F,\qquad Y=JL^\ell|_F=u v
\]
have \(R\) invertible and \(u=Jz\ne0,\ v=w|_F\ne0\), since \(z\in\ker L\) and there is no
common kernel. They act irreducibly. A common invariant \(0\ne U\subsetneq F\) would make
\(\sum_{i=0}^\ell L^i U\) invariant under both letters and proper by projection onto \(F\)
along \(\im L\). Thus \(u,Ru,\ldots,R^{r-1}u\) form a basis, since their span is invariant
under both \(R,Y\).

\proofstep{The possible missing functional}
Apply the restriction lemma of \S\ref{sec:1.2} to the column phases above and to the row spaces
\[
  G_i=\row(JL^i),\qquad 0\le i<\ell .
\]
The row transports are multiplication by \(L\) and finally by \(J\). Indeed
\(\rank(JL^{\ell-1}J)=r\), so all intermediate ranks are \(r\), and the final row space is
\(G_0\). Thus both restrictions, to \(F\) on columns and \(G_0\) on rows, are full by
length \(np-\ell=N-\ell\). For \(0\le i<\ell\) this gives
\[
  V_N\supseteq V_{N-1-i}J L^i=M J L^i,\qquad
  V_N\supseteq L^i J V_{N-1-i}= L^i J M .
\]
For the second equality an arbitrary right action on \(\row(L^iJ)\subseteq G_0\) extends
to \(G_0\). The first equality uses \(\im(JL^i)\subseteq F\).

The \(G_i\) sum directly. In a row dependence take the largest occupied index \(i\) and
multiply by \(L^{\ell-1-i}J\). Earlier terms vanish, and right multiplication is injective
on \(G_i\) by the transport isomorphisms. Their common annihilator in \(E\) is therefore a
line \(\mathbb C x\). Moreover \(L^\ell x\ne0\), since \(JL^i x=0\) for \(0\le i<\ell\)
and a first vanishing power of \(L\) by that time would give a nonzero common kernel
vector. The inclusions give all maps killing \(x\) and all maps into \(W\). Their sum is
precisely the kernel of \(M\to E/W,\ X\mapsto Xx+W\), of codimension one. Deficiency
consequently requires
\begin{equation}\label{eq:31}
  V_N x\subset W.
\end{equation}

\proofstep{Return times to the remaining line}
Whenever \(vR^{s-1}u\ne0\) for \(s\ge1\), the line \(\mathbb C z\) returns nontrivially to
itself at length \(s\ell+1\). Apply \(J\), then \(s-1\) copies of the return \(R\), then
\(L^\ell\). If such an \(s<r\) exists, put \(m=s\ell+1\le p-\ell+1\). As in \S\ref{sec:2.1} the
inclusions \(V_j z\subseteq V_{j+m}z\) are strict until fullness, so \(V_{pm} z=E\), and
this persists. The rows \(wV_i\), \(0\le i\le p\), cumulatively span \(E^*\). The cuts
\(V_{pm+p-i}L^\ell V_i\) therefore give fullness at
\[
  pm+p+\ell\le N,\qquad (\ell-1)p\ge\ell .
\]
This is impossible. Cyclicity of \(u\) now forces the first such \(s\) to be \(r\).

\begin{lemma}[Support of a reciprocal series]\label{lem:support}
Let \(q(0)=1,\ \deg q=r\ge2\), and let \(D\) be the support of \(1/q\) as a power series,
including zero. For every integer \(\ell\ge2\),
\[
  \ell r\ \text{is a sum of exactly }\ell(r-1)
  \text{ members of }D\text{ with repetitions}.
\]
\end{lemma}
\begin{proof}
First suppose \(r\) is a sum of at most \(r-1\) positive members. Repeat the sum \(\ell\)
times and pad by zeros. Otherwise write \(1/q=1+H\). The coefficient at \(r\) of
\(\sum_{j=0}^r(-H)^j\) is nonzero because it is the leading coefficient of \(q\). Only
\(j=r\) can contribute. Thus \(1\in D\), and \(2,\ldots,r\) are absent, since any such
member could be completed to \(r\) by ones. Writing \(b\ne0\) for the linear coefficient
of \(H\), we have
\[
  q(z)=\sum_{j=0}^r(-bz)^j,\qquad
  \frac1{q(z)}=\frac{1+bz}{1-(-bz)^{r+1}} .
\]
In particular every nonnegative multiple of \(r+1\) and its successor are in \(D\). Write
\(\ell r=a(r+1)+c,\ 0\le c\le r\). Use one term \(a(r+1)\) if \(c=0\). Otherwise use
\(a(r+1)+1\) and \(c-1\) ones. This costs at most \(r\le\ell(r-1)\) terms and again allows
zero padding.
\end{proof}

Apply Lemma~\ref{lem:support} to \(q(z')=\det(I_F-z'R)\), of degree \(r\) since \(R\) is
invertible. The series \(v(I_F-z'R)^{-1}u\) has numerator of degree at most \(r-1\) over
\(q\), by the adjugate formula. Its first nonzero term has degree \(r-1\), so
\[
  \sum_{j\ge0} vR^{r-1+j}u\,(z')^j
  =\frac{v R^{r-1}u}{q(z')}.
\]
Thus every \(j\in D\) supplies a return at length \(n+j\ell\). Start at \(x\), apply
\(L^\ell\), then use the \(p-\ell=\ell(r-1)\) returns provided by the fact. Their excess
parameters sum to \(\ell r=p\), giving total length
\[
  \ell+(p-\ell)n+\ell p=N .
\]
The result is a nonzero multiple of \(z\), contradicting \eqref{eq:31}. This excludes a
transient without assuming any scalar power of \(R\).

\subsection{Two full cycles and the sum of word ranks}\label{sec:9.2}

\begin{lemma}[Two circular counts]\label{lem:cycles}
Let \(A,B\) span a normal pencil, assume \(A+B\) invertible and \(\rank A+\rank B=n\), and
suppose both orderings have full cycles. Then some \(2\le k\le n-2\) satisfies \(\dim
V_k\ge k+2\).
\end{lemma}

\begin{proof}
Let \(C=A+B\). For a binary string \(w\) on \(A,B\) let \(X_w\) be its matrix in ordinary
multiplication order. In this subsection both prefixes and suffixes refer to that order.
Define
\[
  f(h)=\#\{w: |w|=h,\ X_w\ne0\},\qquad
  R(h)=\sum_{|w|=h}\rank X_w .
\]
We use words as strings even if some of their matrices agree. Since
\(\sum_{|w|=h}X_w=C^h\), the row spaces together span \(E^*\) and the images together span
\(E\). Thus \(R(h)\ge n\), with equality exactly when the row spaces sum directly,
equivalently when the images sum directly. Also \(R(1)=n\) by hypothesis.

The count \(f(h)\) increases strictly for \(h\ge1\). Each nonzero word has at least one
nonzero right extension by invertibility of \(C\). Equality of two successive counts would
imply a unique such extension per word and hence at most one continuation at every length,
by looking at successive suffixes. For a full length \(s\) this would give \(\dim X_w
V_s\le1\) even though \(\dim X_wM=n\rank X_w\). Hence \(f(h)\ge h+1\). In particular there
is a least \(k\ge2\) with \(R(k)>n\), and
\[
  k\le f(k-1)\le R(k-1)=n .
\]

\proofstep{The two counts}
For each order take the cycle with multiplicities as in \S\ref{sec:1.4}. Write \(a_w,b_w\) for
the two numbers of occurrences of \(w\), reading the circular lists in matrix order, the
reverse of application order. For \(h<k\) the direct row sum means that each row-space
increment in either order is the entire rank. Thus \(a_w=b_w=\rank X_w\) for every \(w\)
of length \(h<k\).

At length \(k\) fix the first \(k-1\) applications, so that the ordinary matrix suffix is
\(v\) of length \(k-1\). The two possible products are \(A X_v,B X_v\). Their row spaces
are contained in \(\row X_v\), and together span it because their sum as matrices is \(C
X_v\). This group is independent of every other suffix group by \(R(k-1)=n\). Within the
group the two orders give opposite priorities. In the order where \(X_w\) occurs first in
its group, the increment is its full rank. Therefore
\[
  \max(a_w,b_w)=\rank X_w\qquad(|w|=k).
\]
Since both sums of counts are \(n<R(k)\), the arrays differ.

\proofstep{The first length of excess}
Choose an internal string \(u\) of length \(k-2\) on which the counts differ for at least
one choice of endpoints. Allow \(u\) to be empty. The array
\[
  \big(a_{D u H}-b_{D u H}\big)_{D,H\in\{A,B\}}
\]
has zero row and column sums. Indeed deleting the last or the first symbol counts
occurrences of a length-\((k-1)\) string in a circular word, and those counts agree in the
two orders. The array is nonzero, so it has the form
\[
  \begin{pmatrix} t&-t\\-t&t\end{pmatrix},
  \qquad t\ne0 .
\]
After exchanging the two lists we may take \(t>0\). Then the \emph{same} circular word of
length \(n\) contains both \(AuA\) and \(BuB\). These strings have numbers of \(B\)'s
differing by two. Since \(k\le n\), the complementary strings in that circle, each of
length \(n-k\), must likewise have numbers of \(B\)'s differing by two. Consequently
\[
  2\le k\le n-2 .
\]
This bound uses the two orderings and their cyclicity. Either ordering by itself would
only give a bound by \(n\) from the rank sum.

All four products \(D u H\) are nonzero by the nonzero differences. Thus two distinct
length-\((k-1)\) prefixes, \(Au\) and \(Bu\), have both right extensions. As every nonzero
prefix has an extension, we get
\[
  f(k)\ge f(k-1)+2\ge k+2.
\]

\proofstep{Independence at the first excess}
For each nonzero word product \(X_v\) of length \(k-1\), let \(D_v\) project onto its
image along all the other images. Let \(H_v\) act on rows by projection onto its row space
along all the other row spaces, represented by a matrix on the right. Both projections
exist since \(R(k-1)=n\). In any relation among the nonzero products at length \(k\),
multiplying by \(D_v\) on the left selects exactly those terms with prefix \(v\), and
multiplying by \(H_{v'}\) on the right selects the suffix \(v'\). Indeed a product has
image in the image of its prefix and row space in the row space of its suffix. Together
the two selections determine the whole string because \(2(k-1)\ge k\). Thus every nonzero
product has zero coefficient in the relation, even at \(k=2\). We obtain
\[
  d_k=f(k)\ge k+2,
\]
as claimed.
\end{proof}

In the remaining case of \S\ref{sec:9}, the sum of the two singular generators is invertible
since there are only two singular directions. Their ranks sum to \(n\) by \S\ref{sec:7.1}. If
neither order has a transient, Lemma~\ref{lem:cycles} contradicts \eqref{eq:14}. Together
with \S\ref{sec:9.1} this finishes the last case in \S\ref{sec:6}.

\section{The extremal pencils and their layer dimensions}\label{sec:10}

\subsection{Completion of the classification}\label{sec:10.1}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The case \(n=1\) was settled in the introduction. For \(n\ge3\),
Proposition~\ref{prop:rigidity} implies that every normal space with \(V_N\ne M\) is a
pencil. Proposition~\ref{prop:nonzero} and \S\ref{sec:7}--\S\ref{sec:9} force it to contain a
rank-one letter. Proposition~\ref{prop:rankone} leaves exactly types I and II and proves
that each first spans at \(K\). Thus the same argument gives the upper bound and equality.
To remove the parameters of \S\ref{sec:2}, in I replace \(A\) by \(\beta^{-1}A\), in II by
\((-\alpha)^{-1}A\), then use the new cyclic basis and normalize the first nonzero moment
by scaling \(T\). In I the last two moments become \(1,1\). In II the new determinant
polynomial is \(1+z+\cdots+z^n\), giving the stated last column. Every letter of I is
traceless, whereas \(\tr(A)=-1\) in II.

For \(n=2\) the characterization in \S\ref{sec:2.5} gives an independent traceless nilpotent
\(T=u v\) and a letter \(C\) of nonzero trace. Both cyclicity conditions of \S\ref{sec:2} hold
and \(v u=0,\ v C u\ne0\). By \eqref{eq:8} the quadratic coefficient of \(\det(I-zC)\) can
be adjusted freely by adding a multiple of \(T\). Scale \(C\) to trace \(-1\), adjust that
coefficient to 1, and normalize \(v C u=1\). In the cyclic basis the pencil is II, so
there is a single maximizing orbit. The size-two example of I attains three and must
represent the same orbit.

For I the unique missing tensor at length \(N\) relative to the column and row bases in
\S\ref{sec:2.3} is the corner \((p,p)\), also for \(p=1\). Its coordinate functional is of the
form \(X\mapsto l X x\) for a dual row and column of those two bases. For II, \eqref{eq:4}
and its transpose give the hyperplane \eqref{eq:19} since the singular pencil member
obtained by canceling the coefficient of degree \(n\) has eventual rank \(p\). This proves
the last-layer statement.
\end{proof}

\subsection{Counting the layers}\label{sec:10.2}

Let \(n\ge3\), \(H=p\mathbb Z_{\ge0}+n\mathbb Z_{\ge0}\), and
\(d=n+1\). For \(1\le k\le N\) the two profiles are
\begin{align}
 \dim P_{\mathrm I}^k
 &=\mathbf 1_{\{k<n\}}+
 \#\{(i,j)\in\{0,\ldots,p\}^2:k-1-i-j\in H\}, \label{eq:firstprof}\\
 \dim P_{\mathrm{II}}^k
 &=1+\sum_{a\ge0}\max(0,\min(d,k-an)). \label{eq:P}
\end{align}
At every \(k\ge K\) the dimension is \(n^2\) by Theorem~\ref{thm:main}.

\proofstep{Type I}
Write \(B=T\). The count for words containing \(B\) follows from the
tensor basis of \S\ref{sec:2.3}. At \(1\le k<n\) these words have exactly
one \(B\) if nonzero and satisfy \(i+j=k-1\). Their images lie in
\(\langle e_0,\ldots,e_{k-1}\rangle\), whereas \(A^ke_0=e_k\).
For \(k\ge n\) the pure power vanishes. This proves \eqref{eq:firstprof}.
At \(k=n+1\) the allowed sums are \(i+j=n,1,0\), giving
\((n-1)+2+1=n+2\) pairs.

\proofstep{Type II}
Again write \(B=T\). We prove \eqref{eq:P} by representing the
individual tensors in two lists of period \(d\).

Put \(g_i=A^i e_0,\ f_j=e_p^* A^{-1-j}\), with indices taken modulo \(d\). Since \(A^d=I\)
and \(I+A+\cdots+A^{d-1}=0\), the only relation up to scale in each list is the sum of all
its elements. For the columns this follows from the cyclic basis and for the rows from the
moment basis in \S\ref{sec:2} and invertibility of \(A\).

Right normalize the layer by \(A^{-k}\). Its pure power gives \(I\). By the return
description in \S\ref{sec:2}, the terms with \(B\) give exactly the span of
\[
  g_i f_{i-a},\qquad a\ge0,\quad 0\le i<k-an.
\]
Indeed a term \(A^i B A^j\) is available up to nonzero scale if \(k-1=i+j+an+bd\) with all
indices nonnegative, and then \(j-k\equiv-1-i+a\bmod d\). Conversely we can choose \(b=0\)
for each displayed pair. The number of distinct pairs modulo \(d\) is the sum after the
initial 1 in \eqref{eq:P}, since \(a\le n-2\).

After retaining one tensor per residue pair, these tensors are independent. In the full
\(d\)-by-\(d\) array the relations have coefficient arrays \(u_i+v_j\), because the kernel
of the tensor product of the two surjections onto the column and row spaces is the sum
obtained by putting the kernel on either side. This identity follows by choosing a
complement to each kernel. In a relation supported on our pairs both diagonals
\(i-j=n-1,n\pmod d\) have zero coefficients. It follows that \(v_{i-(n-1)}=v_{i-n}\) for
each \(i\), hence \(v\) is constant and the whole array is zero. At \(k=N\) there are
\((n-2)d+n=n^2-2\) such pairs. Since \(\dim V_N=n^2-1\), the identity is independent of
them there. The arrays for smaller \(k\) are nested inside this one, proving \eqref{eq:P}.
At \(k=n+1\) this gives \(1+d+1=n+3\), as claimed.

\section{Three independent letters and recovery of a pencil}\label{sec:11}

In this section \(n\ge3\). We prove the classification at index \(N\)
in Theorem~\ref{thm:gaps} and the incidence assertions of
Theorem~\ref{thm:inc}. We will show that every normal space of
dimension at least three with \(V_{N-1}\ne M\) is similar to one of
\begin{equation}\label{eq:32}
  \Span(A,T,E_{10})
  \quad\text{for the two choices in }\eqref{eq:forms}.
\end{equation}
The argument has two stages. First we bound the dimensions of
\(S\) and \(S^2\) by studying the action of a generic letter on the
quotient by its centralizer. We then pass from this information to a
multiplication law on a plane inside a translate of \(S\).

\subsection{Reduction to two independent commutators}\label{sec:11.1}

Suppose \(V_{N-1}\ne M,\ d=\dim S\ge3\). By persistence this means \(i(S)\ge N\). All the
equality cases at \(K\) in Theorem~\ref{thm:main} have dimension two, so \(i(S)=N\) and
\(V_N=M\). Proposition~\ref{prop:singular} guarantees an invertible letter. Work at the
generic \(C\) over the field of \S\ref{sec:5.1}. Use \eqref{eq:11}--\eqref{eq:13} with
\(k=N-1,\ \epsilon=e=1\). We will need the derivative identity \eqref{eq:16} for cyclic
generic letters proved independently of \eqref{eq:13a}. Since \(\epsilon=1\), the bound in
\eqref{eq:13} allows \(q_j=j+1\). In particular,
\[
  z\in\{0,2\},\qquad 1\le q_1\le2,\qquad q_2\le3.
\]
Indeed \(k\ge5\), \(z\) is even and a generic letter cannot commute with all letters since
their commutant is scalar. When \(z=2\), \(q_1\le1\) and \(V_k\) is the traceless
hyperplane.

We first exclude \(I\in S\) in all sizes \(n\ge3\). Otherwise \(V_j=\sum_{a=0}^j V_a\) by
padding with \(I\). Order words in a basis of \(S\) by length and then lexicographically,
starting with the empty word. Retain each word whose matrix is outside the span of earlier
matrices. Every consecutive factor of a retained word is retained, since replacement by a
linear combination of earlier words would express the entire word in terms of earlier
ones. As \(V_{N-1}\ne V_N\), there is a retained word of length \(N\). It cannot be
constant since \(N\ge n\) and Cayley--Hamilton reduces the \(n\)-th power of any
generator. For each \(1\le j<N\) it has at least two distinct consecutive factors of
length \(j\). Indeed, equality of all adjacent windows would make each pair of adjacent
symbols equal. These retained factors, the empty word and the word itself would give at
least \(2(N-1)+2=2N\) independent matrices, whereas \(2N-n^2=n(n-2)>0\).

If \(q_1=1\), every letter has commutator map of rank at most one on \(S\) by maximality
of generic rank. Take \(C,B\) with \(Y=[C,B]\ne0\). Then \([C,S]=[B,S]=\mathbb F Y\),
writing \(\mathbb F\) for the field of \S\ref{sec:5.1}. For \(D\in S\cap Z(C)\), the image of
\([C+tD,\cdot]\) on \(S\) is that same line because its value on \(C\) is zero and its
value on \(B\) is \(Y+t[D,B]\) with \([D,B]\in\mathbb F Y\), nonzero except possibly at
one parameter. Thus \([D,S]\subseteq\mathbb F Y\). As \(S=(S\cap Z(C))+\mathbb F B\),
write \([X,Z]=\omega(X,Z)Y\) on \(S\) for an alternating form \(\omega\). Its radical is
zero by the scalar commutant and \(I\notin S\). For any nonzero \(D\in S\), the radical on
\(D^{\perp_\omega}\) is \(\mathbb F D\), by nondegeneracy and dimension. Since \(d>2\),
there are \(X,Z\in D^{\perp_\omega}\) with \(\omega(X,Z)=1\). Jacobi gives
\([D,Y]=[D,[X,Z]]=0\). This would make \(Y\) scalar, impossible for a nonzero traceless
matrix.

Thus \(q_1=2,\ z=0\) and \(Z=Z(C)=\mathbb F[C]\). In particular
\begin{equation}\label{eq:33}
  f_1\le1.
\end{equation}
Otherwise \eqref{eq:12} gives \(f_k\ge2+k-1=N\), hence \(f_k=N\), \(V_k\) traceless and
\(f_{k-1}=N-1\). The trace pairing of \S\ref{sec:4.2} gives \(q_1\le1\), a contradiction.

We will track eigenvalue ratios that change as the letter varies. For nonzero \(w\) in the
splitting field put
\[
  h(w)=(\partial_{t_i}w/w)_{1\le i\le d}.
\]
It is additive on products. Call a ratio varying when its \(h\) is nonzero. At least one
ratio of eigenvalues varies. Otherwise all eigenvalues have identical logarithmic
derivatives. The power-sum differentiation in \S\ref{sec:5.3} gives \(D-c_D C\in U=[C,M]\) for
every basis direction \(D\) with \(c_D\) the common logarithmic derivative in that
direction. Thus the image of \(S\) modulo \(U\) has dimension at most one, giving \(f_1\ge
d-1>1\) by \eqref{eq:11}, contrary to \eqref{eq:33}. The argument allows arbitrary fixed
multiplicities.

\subsection{Propagation on the quotient by the centralizer}\label{sec:11.2}

On \(M/Z\) the operator \(\theta=\Ad_C\) is well defined. Put
\[
  W=(L_1+Z)/Z,\quad W_j'=\sum_{i=0}^{j-1}\theta^i W,\quad
  W_\infty'=\sum_{i\ge0}\theta^i W,\qquad b=\dim W_\infty'.
\]
Here \(\dim W=2\). The exact identities
\[
  L_{j+s}=L_j\,\theta^j(L_s),\qquad I\in L_j
\]
give \(W_j'\subseteq (L_j+Z)/Z\). In particular \(\dim(W+\theta W)\le3\).

Use the directed graph on the distinct eigenvalues, with an arrow \(\lambda\to\nu\) for
\(\lambda\ne\nu\) if a block from the generalized \(\lambda\)-space to the generalized
\(\nu\)-space occurs nontrivially in \(L_1\). This is also the graph for \(S\), since
right multiplication by \(C^{-1}\) acts invertibly within each source. It is strongly
connected. Otherwise some vertex cannot reach every vertex, and the sum over its reachable
set is a common proper invariant space. Each arrow ratio \(\nu/\lambda\) occurs as an
eigenvalue on \(W_\infty'\), because projection to that block is a nonzero intertwining
map to a space with just that eigenvalue. On the block the left and right Jordan actions
commute and their nilpotent parts give this assertion by triangularization, as in
\S\ref{sec:5.3}. Projection is well defined on the quotient since \(Z\) has only diagonal
blocks.

There must be at least two distinct varying arrow ratios. There is at least one by
connectivity and additivity of \(h\). A closed walk through such an arrow has product of
ratios one, so its sum of \(h\)'s cannot be a positive multiple of a single nonzero
vector.

\proofstep{Excluding \(b=2\)}
Suppose \(b=2\). Then \(W\) is invariant and its two eigenvalues \(\rho,\sigma\) are the
two varying ratios. Neither equals one. Lift a basis of eigenvectors to elements of
\(L_1\) written \(D+X,\ H+Y\), with \(D,H\in Z\) and \(\theta X=\rho X,\ \theta Y=\sigma
Y\). Indeed \((\theta-\rho)X_0\in Z\) for a representative, and \(\theta-\rho\) acts by
\(1-\rho\) on \(Z\), so a centralizer correction gives an actual eigenvector. The sum of
the ordinary eigenspaces of \(C\) is preserved by \(Z,X,Y\) and hence \(S\), since each
eigenoperator maps eigenvectors to eigenvectors or zero. Thus \(C\) is diagonalizable, and
cyclicity makes its spectrum simple.

Each vertex now has at most one outgoing and one incoming edge of each of the two ratios,
given by entries of \(X,Y\). A walk of two prescribed types from a given vertex has no
cancellation in the corresponding product \(X^2,XY,YX,Y^2\). The off-diagonal projections
of \(L_2\) contain \(X,Y\) and have dimension at most three. In a product of the lifts
with the second lift conjugated by \(\theta\), only the two-edge term can have ratio
outside \(1,\rho,\sigma\). Hence the projections of all four two-edge products onto
entries outside these three ratios span at most a line.

If \(\rho\sigma=1\), the connected spectrum lies on the integer powers of \(\rho\) times a
fixed eigenvalue, with edges changing the exponent by one. The powers are distinct since
\(h(\rho)\ne0\). With \(n\ge3\) and strong connectivity there are at least three
consecutive exponents with both directions on each intervening edge. Thus \(X^2,Y^2\)
supply two distinct new ratios, impossible.

If \(\rho\sigma\ne1\), there is a directed two-edge walk with mixed types by strong
connectivity. Its new ratio is \(\rho\sigma\). In a closed walk using both types, which
exists by strong connectivity, the relation \(a h(\rho)+b' h(\sigma)=0\) for positive
counts \(a,b'\) shows that the two vectors are opposite positive rational multiples. Thus
either same-type double step would give a ratio outside \(1,\rho,\sigma,\rho\sigma\).
There can be no such step. In this event every vertex has only one outgoing type, since it
has an incoming edge and must switch types. Both mixed products occur by following a
closed walk, and their source sets are disjoint. They give two independent projections,
again impossible.

Consequently \(\dim(W+\theta W)=3\) and
\[
  \dim W_j'=\min(j+1,b).
\]
Indeed successive increments are at most one by the surjections induced by \(\theta\) from
\(W_j'/W_{j-1}'\) onto \(W_{j+1}'/W_j'\) for \(j\ge2\), and equality at one step gives invariance.
Since \(2p+1\le N-1\) for all \(n\ge3\), \eqref{eq:13} gives
\begin{equation}\label{eq:34}
  (L_j+Z)/Z=W_j'\qquad(1\le j\le\min(p,b-1)).
\end{equation}

Suppose \(3\le b\le p\). For each eigenvector \(x\) at \(\lambda\), evaluation modulo
\(\mathbb F x\) is well defined on \(M/Z\) since \(Zx=\mathbb F x\). It intertwines
\(\theta\) with \(C/\lambda\) on \(E/\mathbb F x\). The spaces \(V_j x=L_j x\) contain
\(x\), are nested, and grow strictly until full. By \eqref{eq:34} at \(j=b-1\), the
evaluation of \(W_\infty'=W_{b-1}'\) has dimension \(\dim V_{b-1}x-1\ge b-1\). Thus its
kernel has dimension at most one.

For each varying arrow ratio \(\rho\) choose a \(\lambda\) with \(\rho\lambda\) absent
from the spectrum. Such a choice exists since a permutation of this finite nonzero
spectrum would make \(\rho\) a root of unity. Take an eigenvector \(x\) at this
\(\lambda\). Every eigenclass in \(W_\infty'\) of eigenvalue \(\rho\) is killed by
evaluation at \(x\), since the target has no such eigenvalue. Thus the kernel is exactly a
line. If this line were outside \(W\), evaluation would be injective on \(W\), giving
\(\dim V_1 x=3\). It would follow that
\[
  \dim V_{b-1}x\ge\min(n,3+b-2)=b+1,
\]
contradicting the one-dimensional kernel. Thus \(W\) contains the eigenline for each
varying arrow ratio, even though the witnessing \(x\) can depend on the ratio. Two
distinct such ratios give two independent eigenlines in \(W\), making it invariant. This
contradicts \(b>2\), so \(b\ge n\).

Use \eqref{eq:34} at \(p\). For each eigenvector \(x\), \(V_p x=E\) is spanned by \(x\)
and the \(C^a D x\) for \(D\in S,\ 0\le a<p\). A repeated eigenvalue would have just one
Jordan block there. Its last coordinate row would kill \(x\) and all \(D x\) by
\eqref{eq:16} of \S\ref{sec:5.2}, hence all these vectors. Thus the spectrum is simple. In its
eigenbasis \emph{every} off-diagonal position occurs in \(L_1\), by the same evaluation
for the corresponding coordinate vector.

Write \(\mathcal R=\{\lambda_i/\lambda_j:i\ne j\}\) for the distinct off-diagonal ratios.
We will use
\begin{equation}\label{eq:35}
  |\mathcal R|\ge n+1.
\end{equation}
Choose a rational-linear functional to \(\mathbb R\) on the finite-dimensional rational
span of the \(h(\lambda_i)\) separating distinct such vectors. This is possible by
avoiding finitely many proper hyperplanes in the space of choices of values on a rational
basis. Use these real values as heights. There are at least two levels. Reverse sign if
necessary so the lowest level has at most \(\lfloor n/2\rfloor\) members. Ratios from one
member there to the other \(n-1\) members of the spectrum are distinct with nonnegative
height difference. At least \(\lceil n/2\rceil\) of their inverses have negative
difference. This proves \eqref{eq:35}.

In the eigenbasis of \(C\), identify \(M/Z\) with the off-diagonal coordinates. The
operator \(\theta\) acts there by multiplication in position \((i,j)\) by
\(\lambda_i/\lambda_j\). We shall use the following two descriptions of \(W\) in the
off-diagonal coordinates of \(M/Z\). By \eqref{eq:34}, \(\dim(W\cap\theta W)=1\). Take a
nonzero \(X_0\in W\) with \(\theta X_0\in W\). If they are independent, write \(W=\langle
X,\theta X\rangle\) with \(X=X_0\). Then \(X\) has every off-diagonal entry nonzero.
Otherwise write \(W=\langle Y,X\rangle\) with \(Y=X_0,\ \theta Y=\rho Y,\ \rho\ne1\). In
this case \(Y\) has at most one nonzero entry per row and per column, since the
eigenvalues of \(C\) are distinct. Off the diagonal, \(X\) is nonzero wherever \(Y\)
vanishes. Both descriptions use occurrence of every off-diagonal position, and in either
one \(b\ge|\mathcal R|\) by projection to the ratio eigenspaces.

\subsection{Rank-one products of eigenvectors and the first two layers}\label{sec:11.3}

\begin{lemma}[A right and a left eigenvector of a generic letter]\label{lem:moving}
Let \(S\) be a normal complex space of size \(n\ge2\) with a generic invertible letter
\(C\) over the field of \S\ref{sec:5.1}. Suppose that for some \(s\ge1\), after scalar
extension \(V_s\) contains \(x l\ne0\) with \(Cx=\lambda x,\ lC=\mu l\). Then
\begin{equation}\label{eq:36}
  i(S)\le s+2p-1.
\end{equation}
The two eigenvalues need not coincide.
\end{lemma}
\begin{proof}
We have \(l V_p=E^*\) after extension, by cumulative reachability and padding by \(C\) on
the left. Suppose the complex layer at \(s+2p-1\) were proper. Choose a \emph{constant}
nonzero matrix \(T_0\) annihilating it for the trace pairing. After extension the layer
contains \(V_{p-1}x l V_p\), hence \(u v\) for every \(u\in V_{p-1}x\) and every row
\(v\). Thus \(v T_0 u=\tr(T_0 u v)=0\), giving \(T_0 V_{p-1}x=0\). Right padding with
\(C\) gives \(T_0 V_i x=0\) for \(0\le i\le p-1\).

Write \(x=\sum_a \xi_a u_a\) with the \(\xi_a\) a complex basis of the span of its
coordinates and the \(u_a\) constant complex columns. These columns are independent by the
rank of the coordinate expansion. Their span \(D\) has dimension at least two. Otherwise a
constant line would be invariant under the generic \(C\), hence under each basis letter by
comparing the independent parameters. For every constant word \(W_0\) of length at most
\(p-1\), comparing coefficients of the \(\xi_a\) in \(T_0 W_0 x=0\) now gives \(T_0 W_0
D=0\). Starting at \(D\), the cumulative spans grow strictly until full by irreducibility,
so they reach all of \(E\) within \(n-2=p-1\) steps. This contradicts \(T_0\ne0\), proving
\eqref{eq:36}.
\end{proof}

Return to \(i(S)=N,\ d\ge3\), and write \(H_s=L_s\cap Z\). We now prove \(H_s=\mathbb F
I\) for \(s=1,2\). For any diagonal \(H\in H_s\),
\begin{equation}\label{eq:37}
  L_1 H,\quad H\theta^s L_1\ \subseteq L_{s+1}.
\end{equation}
Indeed \(L_{a+b}=L_a\theta^a L_b\) and \(\theta H=H\). To test a nonscalar \(H\) we may
use the equality of the projected space with \(W_{s+1}'\) from \eqref{eq:34}. This is
immediate when \(s+1\le p\), since \(b\ge|\mathcal R|\ge n+1\). When \(s=2,\ n=3\), strict
growth to dimension nine at six gives \(\dim L_3\le6\). A nonscalar in \(H_2\subset H_3\)
would give \(q_3\le4\), and the projected space already contains \(W_3'\) of dimension
four. This proves the required equality in that case as well.

Suppose first \(s<n-1\). If \(W=\langle X,\theta X\rangle\), multiply lifts of both
generators by \(H\) on the right in \eqref{eq:37}. The off-diagonal span at \(s+1\) is
\(\langle X,\ldots,\theta^{s+1}X\rangle\). Dividing at each off-diagonal position by
\(X_{ij}\) gives polynomials \(P,Q\) of degree at most \(s+1\) with
\[
  H_{jj}=P(z),\qquad zH_{jj}=Q(z),\qquad
  z=\lambda_i/\lambda_j,\quad i\ne j.
\]
There are at least \(n+1>s+2\) ratios, so \(zP-Q=0\) identically and \(\deg P\le s\). Each
column has \(n-1>s\) distinct arguments, forcing \(P\) constant and \(H\) scalar.

If \(W=\langle Y,X\rangle\) as above, the off-diagonal span at \(s+1\) is \(\langle
Y,X,\ldots,\theta^s X\rangle\). The product of a lift of \(Y\) with \(H\) on the right
gives \(YH\in\mathbb F Y\). Indeed the polynomial of degree at most \(s\) multiplying
\(X\) must vanish at every ratio different from \(\rho\). There are at least \(n>s\) such
ratios by \eqref{eq:35}. If \(Y\) has no zero column, \(H\) is scalar. Otherwise a lift of
\(X\) similarly gives \(H_{jj}=P(z)\) outside the diagonal and the support of \(Y\), with
\(\deg P\le s\). A zero column of \(Y\) forces \(P\) constant, and every column has some
off-diagonal position outside the support of \(Y\). This proves the assertion for
\(s<n-1\).

It remains to test a nonscalar \(H\in H_2\) in size three. Its diagonal entries must be
pairwise distinct. Otherwise subtracting a scalar identity isolates a rank-one spectral
projector in \(L_2\), hence in \(V_2=L_2 C^2\) up to nonzero scale. This contradicts
Lemma~\ref{lem:moving} since \(2+2p-1=5<N\).

First suppose \(W=\langle Y,X\rangle\) with \(\theta Y=\rho Y\). As above \(YH\in\mathbb F
Y\), since there are at least three ratios different from \(\rho\) and the polynomial
multiplying \(X\) has degree at most two. The distinct diagonal entries of \(H\) force
\(Y\) to have just one occupied column. It has at most one entry per column, so \(Y\) is a
nonzero multiple of a matrix unit in the eigenbasis. For a lift \(G\in L_1\) of \(Y\), its
diagonal part cancels in
\[
  \theta G-G=(\rho-1)Y\in L_2 .
\]
Thus \(YC^2\in V_2\) is a nonzero product of a right and a left eigenvector of \(C\).
Again \eqref{eq:36} contradicts \(i(S)=6\).

\proofstep{The six off-diagonal coordinates}
It remains that \(W=\langle X,\theta X\rangle\). Use \eqref{eq:37} at \(s=2\) as above to
obtain \(H_{jj}=P(z)\) and \(zH_{jj}=Q(z)\) of degrees at most three on the ratios
\(z=\lambda_i/\lambda_j\), \(i\ne j\). No two distinct positions have the same ratio. Such
positions could not be in the same column, and equality of their ratios would give equal
diagonal entries of \(H\) in different columns. Thus there are six arguments and \(zP-Q\)
vanishes identically. Since \(\deg Q\le3\), this gives \(\deg P\le2\). The degree is
exactly two, since \(P\) is nonconstant and takes the same value at both arguments of each
column.

In column \(j\) the sum of the two roots of \(P(z)-H_{jj}\) equals \(\tr(C)/\lambda_j-1\).
This sum is independent of \(j\), forcing \(\tr C=0\). The sum is therefore \(-1\), so
\[
  P(z)=a+b_0(z+z^2),\qquad b_0\ne0 .
\]
Write \(\sigma=\tfrac12\tr(C^2)\), \(\eta=\det C\ne0\). The characteristic polynomial is
\(t^3-\sigma t-\eta\). For any ordered pair \(x=\lambda_i,\ y=\lambda_j\), \(i\ne j\), the
omitted eigenvalue is \(c=-x-y\). Hence
\[
  \sigma=x^2+xy+y^2,\qquad
  H=(a-b_0)I+b_0\sigma C^{-2}.
\]
Nonscalarity gives \(\sigma\ne0\). Since \(H,I\in L_2\), we have \(C^{-2}\in L_2\), that
is, \(I\in V_2\). Thus \(C\in V_3\) and \(C^3-\sigma C=\eta I\) gives \(I\in V_3\).
Padding each of the two layers by the identity in the other one now gives the exact-length
inclusion
\[
  Z=\langle I,C,C^2\rangle\subset V_2+V_3\subseteq V_5 .
\]

For \(s=2,3\) the off-diagonal projection of \(L_s\) contains \(X,\theta
X,\ldots,\theta^sX\) by \(W_s'\subseteq (L_s+Z)/Z\). Passing to \(V_s=L_s C^s\) and
dividing coordinate \((i,j)\) by the fixed nonzero \(X_{ij}\), we obtain in the scaled
projection the evaluations of all monomials \(x^a y^{s-a}\) for \(0\le a\le s\). In the
sum of the two scaled projections consider the following six polynomials, with their
values expressed using the omitted eigenvalue.
\[
  \begin{array}{cc|cc}
  \text{symmetric}&\text{value}&\text{alternating}&\text{value divided by }x-y\\ \hline
  (x+y)^2&c^2&(x-y)(x+y)&-c\\
  xy&c^2-\sigma&(x-y)(x+y)^2&c^2\\
  (x+y)^3&-\sigma c-\eta&(x-y)xy&c^2-\sigma
  \end{array}
\]
Indeed \(xy=c^2-\sigma\) and \(c^3=\sigma c+\eta\). Each value column spans the functions
\(1,c,c^2\) since \(\sigma\ne0\), hence all functions on the three omitted eigenvalues by
Vandermonde independence. Division by \(x-y\) identifies alternating functions of the
ordered pair with functions of the omitted eigenvalue. Symmetric and alternating functions
together give all six coordinates by taking the half-sum and half-difference under
reversal. Undoing the coordinate scalings, \(V_5\) therefore projects onto the entire
off-diagonal space. It already contains \(Z\), so \(V_5=M_3(\mathbb F)\), contradicting
\(i(S)=6\).

This finishes the proof that
\[
  H_1=H_2=\mathbb F I,\qquad \dim L_1=3,\qquad\dim L_2=4,
\]
where the dimensions follow from \eqref{eq:34}.

\subsection{The intersection of consecutive translates}\label{sec:11.4}

We give a subspace argument that applies in every size \(n\ge3\). Put \(L=L_1\) and
\(U_0=L\cap\theta^{-1}L\). The two translates \(L,\theta L\) are distinct by \S\ref{sec:4}, and
\(L_2=L\,\theta L\) contains their sum. The dimensions just proved give
\[
  L_2=L+\theta L,\qquad \dim U_0=2,\qquad I\in U_0 .
\]
We claim \(\theta U_0\ne U_0\). Suppose otherwise. The trace splits \(U_0\) into the
scalar line and a \(\theta\)-stable line spanned by \(Y\ne0\), say \(\theta Y=\rho Y\).
Here \(\rho\ne1\) since \(H_1=\mathbb F I\). Write \(L=U_0+\mathbb F F\). The classes of
\(F,\theta F,\theta^2 F\) modulo \(U_0\) are independent. Independence of the first two
follows from \(\dim L_2=4\), and dependence of the third would make \(L_2\) invariant,
contrary to \S\ref{sec:4}. In particular any three consecutive such classes are independent.
Since \(U_0^2\subset L_2\) is \(\theta\)-stable, it lies in \(L_2\cap\theta
L_2\cap\theta^{-1}L_2=U_0\), by the same independence. In detail the first two spaces
intersect in \(U_0+\mathbb F\theta F\), and the third drops that line. Therefore \(Y^2\in
U_0\). Its weight \(\rho^2\ne\rho\) implies either \(Y^2=0\) or \(\rho=-1\) and, after
scaling, \(Y^2=I\).

On \(M/U_0\) both multiplications by \(Y\) are now well defined. Write \(R\) for right
multiplication, \(D\) for left multiplication and \(f=F+U_0\). The inclusions \(FY\in
L_2,\ Y\theta F\in L_2\) imply
\[
  R f=(a+b_0\theta)f,\qquad D f=(c+d_0\theta^{-1})f
\]
for scalars, using \(\theta^{-1}\) on the second inclusion. Each operator \(T\in\{R,D\}\)
satisfies \(\theta T=\rho T\theta\). If \(Y^2=\epsilon I\), \(\epsilon=0,1\), then
\[
  (a+b_0\rho^{-1}\theta)(a+b_0\theta)f=\epsilon f,\qquad
  (c+d_0\rho\theta^{-1})(c+d_0\theta^{-1})f=\epsilon f .
\]
The independence of three consecutive iterates forces \(b_0=d_0=0,\ a^2=c^2=\epsilon\).

If \(\epsilon=0\), then \(FY\in U_0\) is singular, so it is a multiple of \(Y\) since
\(Y^2=0\). The nonzero proper image of \(Y\) is preserved by \(F,Y,C\), hence by \(S=L
C\), a contradiction. Thus \(\epsilon=1,\ \rho=-1\). The two nonzero eigenspaces of \(Y\)
are interchanged by \(C\). In their block decomposition
\[
  FY-aF,\qquad YF-cF\ \in U_0 .
\]
A nonzero off-diagonal block of \(F\) must therefore have input sign \(a\) and output sign
\(c\). If \(a=c\), all letters interchange the two spaces, impossible at any full length.
If \(a\ne c\), on each diagonal block one of the two relations has nonzero coefficient on
that block, making it scalar. Subtract an element of \(U_0\) from \(F\) to kill both
diagonal blocks. Then \(YFY=-F\).

Here genericity rules out the last possibility. Since \(YCY=-C\), the polynomial
\(\tr(C^{2h+1})\) vanishes identically on \(S\) for each \(h\ge0\). Its derivative at
\(C\) in every constant direction \(B\in S\) gives \(\tr(C^{2h}B)=0\). By linearity this
holds for the extended direction \(B=FC\), so \(\tr(C^{2h+1}F)=0\). Also
\(\tr(C^{2h}F)=0\) by conjugation by \(Y\). Cyclicity of \(C\) now gives \(F\in
Z^\perp=U\). We also have \(Y\in U\) since \((\theta-I)Y=-2Y\). These independent elements
in \(L_1\cap U\) contradict \eqref{eq:33}, proving the claim.

\subsection{Recovering the pencil}\label{sec:11.5}

We can now work entirely over \(\mathbb C\). To make this step explicit, the properties of
the generic letter used from here on are
\begin{equation}\label{eq:tests}
  \begin{gathered}\dim L_1=3,\qquad\dim L_2=4,\qquad
  \theta L_j\ne L_j\ (j=1,2),\\
  \dim(L_1\cap\theta^{-1}L_1\cap\theta L_1)=1.\end{gathered}
\end{equation}
The last space is \(U_0\cap\theta U_0\), the intersection of two distinct planes
containing \(I\) by \S\ref{sec:11.4}. All four tests hold for generic complex invertible \(C\).
Indeed the sum dimensions are ranks of concatenated bases. To compute the triple
intersection, take the nullity of \((X,Y,Z')\mapsto(X-Y,X-Z')\) on the direct product of
the three spaces, using the indicated translates of a basis of \(SC^{-1}\). The entries in
these tests are rational functions of the coordinates of \(C\). Clear denominators and
retain one nonzero maximal minor per rank, along with \(\det C\ne0\). Larger minors vanish
identically, so these conditions suffice.

\begin{lemma}[Recovery from two layers]\label{lem:local}
For any \(S\) and invertible \(C\in S\) satisfying \eqref{eq:tests}, the plane \(P=S\cap
C^{-1}SC\) satisfies \(PC^{-1}P=P,\ P^2C^{-1}=S\). In particular the tests alone suffice
to recover every homogeneous layer.
\end{lemma}

\begin{proof}
Write \(U_0=L_1\cap\theta^{-1}L_1\). Since \(L_2=L_1\theta L_1\) contains the two distinct
three-dimensional spaces \(L_1,\theta L_1\), it equals their sum, and \(\dim U_0=2\).
Choose any \(F\) with \(U_0=\langle I,F\rangle\) and put \(F_i=\theta^i F\). The triple
intersection condition gives \(\theta F\notin U_0\) and thus
\[
  L_1=U_0+\theta U_0=\langle I,F_0,F_1\rangle,\qquad
  L_2=\langle I,F_0,F_1,F_2\rangle .
\]
The five matrices \(I,F_0,F_1,F_2,F_3\) are independent since otherwise \(\theta L_2=L_2\).
We prove the two product identities
\begin{equation}\label{eq:38}
  U_0^2=U_0,\qquad U_0\,\theta U_0=L_1 .
\end{equation}
First \(F_0F_1,F_1F_2\in L_1\theta L_1=L_2\), and the second is the conjugate of the first. Thus
\[
  F_0F_1\in L_2\cap\theta^{-1} L_2=L_1
\]
by independence, also after translating the independent list by \(\theta^{-1}\). This
already proves \(U_0\,\theta U_0=L_1\).

For closure of \(U_0\), use \(F_1^2\in L_2\) and expand
\[
  F_1^2=tI+uF_0+vF_1+wF_2 .
\]
Now \(F_0F_1^2=(F_0F_1)F_1\in L_1\theta L_1=L_2\) and \(F_0F_2\in L_2\). Multiplying the
expansion on the left by \(F_0\) shows that \(u\ne0\) would imply \(F_0^2\in L_2\). Then
\(F_1^2\in\theta L_2\), so \(u=0\) by independence, a contradiction. Similarly
\(F_1^2F_2=F_1(F_1F_2)\in L_2\), since \(F_1F_2\in\theta L_1\). Multiplication on the
right by \(F_2\) shows that \(w\ne0\) would force \(F_2^2\in L_2\), hence
\(F_1^2\in\theta^{-1}L_2\) and \(w=0\). Thus \(F_0^2\in\langle I,F_0\rangle\) after
shifting back, which proves \eqref{eq:38}.

Set
\[
  P=U_0 C=S\cap C^{-1}SC .
\]
The equality follows because \(BC^{-1}\in U_0\) means exactly \(B\in S,\ CBC^{-1}\in S\).
Undoing normalization in \eqref{eq:38} gives
\[
  P C^{-1}P=P,\qquad P^2 C^{-1}=S .
\]
In particular \(C\in P\).
\end{proof}

\proofstep{Proof of the three-dimensional classification}
For any such \(P,C\) the exact length identity is
\begin{equation}\label{eq:39}
  S^j=P^{j+1} C^{-1}\qquad(j\ge1).
\end{equation}
It holds at \(j=1\). The induction step uses only associativity of products of spaces,
\[
  (P^{j+1}C^{-1})(P^2 C^{-1})
  =P^j(PC^{-1}P)P C^{-1}=P^{j+2}C^{-1}.
\]
Thus \(S^{N-1}\ne M,\ S^N=M\) give \(P^N\ne M,\ P^{N+1}=M\). In particular \(P\) is a
normal pencil of index \(K\). Thus the intersection in Lemma~\ref{lem:local} produces an
extremal pencil inside \(S\).

By Theorem~\ref{thm:main} we can now put \(P\) in form I or II. Write \(T=e_0 v,\ C=xA+yT\) with \(x\ne0\). In I we have \(e_0^* C=yv\) and in II we have \(e_0^*
C=(y-x)v\). Write \(c\ne0\) for this row multiplier, nonzero by invertibility. In both
cases \(Ce_0=xe_1\), hence
\[
  TC^{-1}=c^{-1}e_0e_0^*,\qquad CTC^{-1}=(x/c)E_{10}.
\]
Since \(P=\langle C,T\rangle\) and \(T^2=0\) for \(n\ge3\), expansion gives \(P^2
C^{-1}=P+\mathbb C E_{10}\). This proves necessity in \eqref{eq:32}.

Conversely, take \(C=A+T\) in I and \(C=A\) in II. Both are invertible by the determinant
polynomials of \S\ref{sec:2}. Here \(TC^{-1}T=c^{-1}T\) gives \(PC^{-1}P=P\), and
\(P^2C^{-1}=P+\mathbb C E_{10}\) as just shown. Thus \eqref{eq:39} proves the shift for
every \(j\ge1\) and index \(N\) in each case. The dimension is three. Indeed if \(E_{10}\)
were in the pencil then evaluation at \(e_0\) would force coefficient one on \(A\),
inconsistent with the \(e_2\)-coordinate at \(e_1\). Trace distinguishes the two spaces.
If \(H\) spans the trace annihilator of \(P^N\), then \(CH\) spans that of \(P^N C^{-1}\)
by cyclicity, preserving rank. This proves the classification in \eqref{eq:32} and the
assertions about the layers.

\subsection{Pencils through an invertible letter and extensions of a fixed pencil}\label{sec:11.6}

\begin{proof}[Proof of Theorem~\ref{thm:inc}]
We now count actual subspaces. Put \(\Ad_C(H)=CHC^{-1}\). For a fixed pencil \(P\) of
index \(K\) and any invertible \(C\in P\), write \(S_\pm=P+\Ad_{C^{\pm1}}(P)\). In either
normal form \(S_+=P+\langle E_{10}\rangle\) by \S\ref{sec:11.5}. We have \(S_-=C^{-1}S_+C\), so
both have dimension three and index \(N\). They are distinct. In I and II respectively
direct multiplication for \(C=xA+yT\) gives
\[
  C^{-1}TC=
  \begin{cases}
  (x/y)e_p(e_{p-2}^*+e_{p-1}^*) &\text{in I},\\
  (x/(y-x))(\sum_{j=0}^p e_j)(e_{p-1}^*-e_p^*) &\text{in II}.
  \end{cases}
\]
Indeed \(C e_p=y e_0\) in I and \(C\sum_j e_j=(y-x)e_0\) in II. In I the entry \((p,p-2)\)
is zero throughout \(S_+\). In II the column at \(p-1\) lies in \(\mathbb C e_p\)
throughout \(S_+\). These tests exclude the displayed matrices from \(S_+\). Both spaces
are independent of which invertible \(C\in P\) is chosen.

\proofstep{Pencils through an invertible letter}
We next remove the genericity assumption on the invertible letter. In either space
\eqref{eq:32} put \(D=E_{10}\), and write \(T=e_0 v\). For any
\[
  C=xA+yT+zD,\qquad
  \sigma=\begin{cases} y &\text{in I},\\ y-x&\text{in II},\end{cases}
\]
we have \(Ce_0=(x+z)e_1,\ e_0^*C=\sigma v\), and
\[
  \det C=(-1)^p(x+z)x^{p-1}\sigma .
\]
In I the last column forces use of row zero in the determinant. In II all the columns
before the last are multiples of successive basis vectors and leave only row zero for the
last column. Fix any invertible \(C\) from now on, so \(x,\ x+z,\ \sigma\) are nonzero.

The pencil \(P_+=\langle C,T\rangle\) is maximizing. Indeed put \(a=(x+z)/x\). Conjugation
by \(\operatorname{diag}(1,a,\ldots,a)\) takes the original pencil to \(\langle
A+(a-1)D,T\rangle=P_+\). It scales \(T\) by \(a^{-1}\) and modifies the first shift as
indicated. In II it also adds \((1-a^{-1})T\) to the shifted generator via its last
column, leaving this span unchanged. Moreover
\[
  C T C^{-1}=\frac{x+z}{\sigma}D,\qquad
  P_-=C P_+ C^{-1}=\langle C,D\rangle .
\]
This gives a second maximizing pencil, distinct since \(x\ne0\).

To prove exhaustion we determine the rank-one lines of \(S\). For a general letter
\(X=x'A+y'T+z'D\) with \(x'=0\), only \(T,D\) give such lines, since both their column
factors and their row factors are independent. If \(x'\ne0\) and \(n\ge4\), the images of
\(e_1,e_2\) have independent projections onto \(\langle e_2,e_3\rangle\). In size three in
II, \(Xe_1=x'e_2\) and \(Xe_2\) has nonzero \(e_1\)-coordinate. In size three in I,
\(Xe_1=x'e_2+y'e_0\) forces \(Xe_0=(x'+z')e_1\) and \(Xe_2=y'e_0\) both to vanish for rank
one. This leaves precisely one extra line, generated by \(A-D=E_{21}\).

In that exceptional case \(\langle C,A-D\rangle\) contains \(C-x(A-D)=yT+(x+z)D\). This
letter is singular, and its restriction to \(\langle e_0,e_1\rangle\) has square
\(y(x+z)I\ne0\). The pencil cannot be I since every singular letter in I is nilpotent. It
cannot be II since the entire ambient space in this case is traceless. Thus the extra line
gives no maximizing pencil. By Theorem~\ref{thm:main} every maximizing pencil contains a
rank-one letter, so \(P_+,P_-\) exhaust the possibilities through \(C\).

We have \(P_+\subseteq S\cap C^{-1}SC\). This inclusion is equality, since \(CDC^{-1}\)
has rank one and image line \(\mathbb C Ce_1\). That line has a nonzero \(e_2\)-coordinate
and, in the exceptional size-three case in I, also a nonzero \(e_0\)-coordinate \(y\). It
is therefore different from the image of every rank-one line in \(S\). Conjugating the
equality gives \(P_-=S\cap CSC^{-1}\). As each maximizing pencil contains an invertible
letter, the complete list in these coordinates consists of the two families
\[
  \langle T,A+(a-1)D\rangle\quad(a\ne0),\qquad
  \langle D,A+bT\rangle\quad
  (b\ne0\ \text{in I},\ b\ne1\ \text{in II}).
\]
Every displayed parameter occurs by the determinant formula, choosing \(x=1,\ z=a-1,\ y=b\) with the other parameter admissible.

Finally suppose a fixed maximizing pencil \(P\) is strictly contained in a space \(S\) of
index \(N\). By \eqref{eq:32}, \(S\) has dimension three. Fix any invertible \(C\in P\),
which exists by Theorem~\ref{thm:main}. In the coordinates just used \(P=P_+\) or
\(P=P_-\), and \(S=P_++P_-\) with \(P_-=CP_+C^{-1}\). Thus \(S=P+CPC^{-1}\) or
\(S=P+C^{-1}PC\). Both distinct extensions have already been constructed, proving both
incidence assertions. For the intersection \(P_+=\langle C,T\rangle\), the identities
\(TC^{-1}T=\sigma^{-1}T\) and \(CTC^{-1}=((x+z)/\sigma)D\) give \(P_+C^{-1}P_+=P_+\) and
\(P_+^2C^{-1}=S\). Thus \eqref{eq:39} applies to every such \(C\).
\end{proof}

\section{Sharpness with four or more independent letters}\label{sec:12}

For every \(n\ge3\), \S\ref{sec:11} gives \(i(S)\le K-2\) if \(\dim S\ge4\), and gives the same
bound if \(\dim S\ge3\) and \(S\) has no rank-one letter. Proposition~\ref{prop:singular}
gives it for entirely singular spaces.
\begin{proposition}[Nested spaces on the Wielandt graph]\label{prop:nested}
For every \(n\ge2\) there are nested normal spaces \(S_1\subsetneq\cdots\subsetneq S_n\) satisfying
\[
  \dim S_h=h+1,\qquad i(S_h)=K-(h-1),\qquad 1\le h\le n.
\]
\end{proposition}
In particular \(h=3\) proves sharpness for dimension four for all \(n\ge3\), completing
Theorem~\ref{thm:gaps} once Proposition~\ref{prop:nested} is proved.

\subsection{Splitting shift edges}\label{sec:12.1}

For \(1\le h\le p\) use type I. Take \(C=A+T\), so \(C\) is invertible by \eqref{eq:8},
and \(F=T C^{-1}=e_0 e_0^*\). Set \(F_i=C^i F C^{-i}\) and
\[
  S_h=\langle C,F_i C:0\le i<h\rangle ,
\]
where the span includes \(C\). For \(1\le i<h\), \(F_i C=E_{i,i-1}\), since \(C^i
e_0=e_i\) and \(e_j^* C=e_{j-1}^*\) for \(1\le j\le p\). These matrix units are
independent of \(C,T\), as seen first at the \((p,p-1)\) entry and then on row zero. Thus
\(\dim S_h=h+1\).

Write \(P=\langle A,T\rangle\). We claim
\begin{equation}\label{eq:40}
  S_h^j C^{-j}=P^{j+h-1}C^{-(j+h-1)}
  \qquad(j\ge1).
\end{equation}
Indeed \(F_i^2=F_i\), and \(F_i F_l=0\) whenever \(0<|l-i|<p\), since \(e_0^*
C^{l-i}e_0=0\). For positive exponents below \(p\) use the shifted columns, and for
exponent \(-d\), \(1\le d<p\), use \(e_0^* C^{-d}=e_d^*\). Products spanning the left side
use \(I\) or one \(F_i\) with \(t\le i\le t+h-1\) at each position \(0\le t<j\). Any
strict decrease in consecutive selected indices is at most \(h-2<p\), killing the product.
Repeated indices collapse. Thus a surviving product is on the right, which allows any
increasing list of indices between 0 and \(j+h-2\). Conversely, successive indices of a
nonzero product on the right must be at distance at least \(p\ge h\). Assign each index
\(i\) to position \(\min(i,j-1)\) on the left. These positions are distinct since at most
one index is in \([j-1,j+h-2]\), and every assigned index is in its permitted interval.
This proves \eqref{eq:40}, including the empty list. Since \(K-h\ge1\), testing
\eqref{eq:40} at \(K-h\) and \(K-h+1\) proves the stated index.

\subsection{Splitting the last pair of edges}\label{sec:12.2}

For \(h=p\), the space is spanned by the \(p\) individual shift edges and the single
matrix \(T=E_{0,p-1}+E_{0,p}\). Define \(S_n\) by splitting \(T\) into its two units as
well. This gives dimension \(n+1\). Products now give exactly the matrix units of directed
walks of the specified length. Put \(H=\langle p,n\rangle\) for the additive monoid and
\(c=p(p-1)\) as in \S\ref{sec:2.3}. For \(p\ge2\) the interval \([c-p,c-2]\) also lies in
\(H\), since it consists of sums of \(p-2\) terms, each equal to \(p\) or \(n\).

This fully split example is the classical Wielandt digraph. Indeed, reversing the basis by
sending zero-based \(e_j\) to one-based \(e_{n-j}\) gives the units \(E_{i,i+1}\) for
\(1\le i<n\), together with \(E_{n1}\) and \(E_{n2}\), as in \cite[Theorem~6 and the units
following Example~7]{ShitovPre}. The index at this endpoint is the graph exponent. We
include the walk calculation to see the exact length and its relation to the preceding
spaces.

At length \(k=p^2+1=K-p\) a walk must visit an edge returning to \(e_0\). For output
\(e_i\) the last such return is followed by \(i\) shifts. From input \(e_p\) the first
return is immediate, so the residual length \(k-1-i\) is at least \(c\) and can be filled
by loops in \(H\). From input \(e_a\), \(0\le a<p\), the first return may be preceded by
either \(j=p-1-a\) or \(j=p-a\) shifts. The residuals \(k-1-i-j\) are consecutive and at
least \(c-p\), so at least one lies in \(H\). For \(p=1\) the larger residual is
nonnegative and \(H=\mathbb Z_{\ge0}\), giving the same conclusion. All units occur. At
\(k-1\) a walk from \(e_p\) to \(e_p\) would require the missing residual \(c-1\). Thus
the first full length is \(K-p\).

For every \(h\) the specified generators can be taken to sum to \(C=A+T\), by isolating
the first \(h-1\) shifts for \(h\le p\) and grouping the remaining shifts, then splitting
\(T\) at \(h=n\). This one sum realizes every index from \((n-1)^2+1\) through \(K\).
This proves Proposition~\ref{prop:nested} and Theorem~\ref{thm:gaps}.

For \(5\le d\le n+1\), the construction gives a lower bound at fixed
dimension \(d\). Whether \(K-(d-2)\) is optimal throughout this range
remains a separate question. Even at \(d=4\), where the maximum is
known, it remains to determine all the equality cases.

\appendix

\section{A family of pencils at the next index}\label{sec:13}

Let \(n\ge2\) and \(J=\sum_{i=0}^{p-1} E_{i+1,i}\). As above put \(H=\langle p,n\rangle\)
and \(c=p(p-1)\).

For complex \(s,b\), set \(A_s=J+sE_{0,p}\), \(B_b=e_0v_b\), \(v_b=e_{p-1}^*+b e_p^*\).
For every \(n\ge2\) the following table gives the outcome for the pencil.

\[
  \begin{array}{c|c}
  \text{Condition}&\text{Outcome}\\ \hline
  s=(-b)^n & \text{No full layer}\\
  s=0,\ b\ne0 & K\\
  s\ne0,\ s\ne(-b)^n & N
  \end{array}
\]

To see this, take the column \(x\) with \(x_j=(-b)^{p-j}\), \(x_p=1\). The first \(p\)
rows \(v_b A_s^j=e_{p-1-j}^*+b e_{p-j}^*\), \(0\le j<p\), are independent and kill \(x\).
The last row is \(b e_0^*+s e_p^*\) and takes value \(\Delta=s+(-1)^p b^n\) on \(x\). At
\(\Delta=0\), \(A_s x=-b x\) and \(B_bx=0\). Otherwise the \(n^2\) tensors \(A_s^iB_b
A_s^j,\ 0\le i,j\le p\), form a basis.

Assume henceforth \(\Delta\ne0\). At any fixed positive length \(k\), words containing a
reset \(B_b\) give precisely the span of basis tensors with \(k-1-i-j\in H\). For
necessity, reduce outer powers using \(A_s^n=sI\) and reduce interior returns using \(B_b
A_s^{h-1}B_b=(v_b A_s^{h-1}e_0)B_b\). A nonzero return requires \(h\equiv p\) or \(0\pmod
n\), with minimum possible lengths \(p,n\) respectively. For sufficiency, a gap \(p\) is
always available, and a cost \(n\) is available either by a reset gap if \(b\ne0\) or by
pure-power padding if \(s\ne0\).

Since \(N-1-2p=c-1\), at \(N\) these words miss exactly the corner \(i=j=p\). Their span
is the hyperplane with functional \(X\mapsto e_p^*Xx\). The unique word without a reset is
\(A_s^N=s^p I\), on which the functional is \(s^p\). At \(N-1\), the two tensors with
\(i+j=2p-1\) are absent because their residual is \(c-1\), so one pure word cannot fill
the layer. At \(K\), every residual is at least \(c\). This proof includes \(p=1\) by
using \(H=\mathbb Z_{\ge0}\), \(c=0\), and treating negative residuals as absent.

In particular \(s=1,\ b=0\) gives the example of Sanz et al.~\cite[Example~1]{SPWC}.
Indeed conjugation by the cyclic shift \(A_1\) preserves that shift and sends
\(B_0=E_{0,p-1}\) to \(E_{1,p}\). The pure power supplies the missing diagonal direction
at \(N\). This proves sharpness of the uniform gap outside the maximizing orbits even for
\(n=2\).

\proofstep{Multiplicity of the determinant test}
Set \(b=1\) and work over \(\mathbb Q[s]\). Form the matrix with one flattened column for
every word of length \(N\). The monic gcd of \emph{all} its \(n^2\)-rowed maximal minors
is
\[
  s^{p}\bigl(s+(-1)^p\bigr)^{n-1}.
\]
Indeed every nonzero reset column is a nonnegative power of \(s\) times a canonical tensor
other than the missing corner. Conversely each such tensor occurs with coefficient one by
inserting the two reset gaps. Any nonzero maximal minor must therefore use the pure
column, and one column from every one of the \(n^2-1\) remaining tensor directions. For
the unscaled representatives the determinant of the complete tensor basis is, up to sign,
\(\Delta^n\). This follows by using the same row basis \(v_1 A_s^j\) in each of the \(n\)
output rows. Its determinant is \(\pm\Delta\), by elimination using the first \(p\) rows
and \(x_p=1\). Replacing the missing corner by \(I\) multiplies the determinant by
\(1/\Delta\), by applying its coordinate functional. Replacing \(I\) by the pure column
supplies \(s^p\). All statements extend as polynomial identities. In particular the
valuation at zero is exactly \(n-1\) even after including every word. Thus the values and
derivatives of these minors through order \(n-2\) all vanish at zero.

\proofstep{Inequivalent pencils at the next index}
Return to general \(s,b\) with \(n\ge3,\ b\ne0\). The two singular lines of the pencil are
spanned by \(B_b\) of rank one and \(L=A_s-(s/b)B_b=J-(s/b)E_{0,p-1}\) of rank \(p\).
Indeed \(\det(xA_s+yB_b)=(-1)^p x^p(sx+by)\), by the unique cycle cover. The two lines are
intrinsic and distinguished by rank. Independent rescaling of \(L,B_b\) and simultaneous
similarity preserve
\[
  -\frac{\tr(L^p)}{p}
  \left(\frac{\tr(L^{p-1}B_b)}
  {\tr(L^p B_b)}\right)^p
  =\frac{s}{b^n}.
\]
Here the three traces are \(-ps/b,1,b\), respectively. The short cycle of \(L\) gives the
first identity. Applying \(v_b\) to \(L^{p-1}e_0=e_{p-1}\) and \(L^p e_0=e_p-(s/b)e_0\)
gives the others. Along \(b=1\) this invariant varies to first order while every maximal
minor vanishes to order at least \(p\) at zero and this order is attained.

Take \(b=1-s,\ 0<s<1/(4n)\). The generators are nonnegative, their sum is identically
\(J+B_1\), and \(b^n\ge1-ns>s\). The corresponding spaces all have index \(N\). The
strictly increasing invariant \(s/(1-s)^n\) distinguishes every pair of parameter values.
At \(s=0\) the same sum gives index \(K\). Even the individual support patterns can be
kept constant by using the spanning generators \((2A_s+B_b)/3,(A_s+2B_b)/3\) throughout.

\section{Pencils with no rank-one letter}\label{sec:ranks}

Theorem~\ref{thm:main} bounds the index of a normal pencil with no
rank-one letter by \(N\) when \(n\ge3\). We prove that this bound is
sharp for every such \(n\). In certain dimensions even the minimum
rank of a nonzero letter can be arbitrarily large along this family.

\subsection{Composite values of \(n-1\)}\label{sec:10.3}

For \emph{every} factorization \(p=r\delta\), \(r,\delta\ge2\), the next index \(N\)
occurs for a pencil of minimum nonzero rank \(r\) whose singular letters are all
nilpotent. Define \(A,T\) by the following columns, with unlisted images zero.

\begin{itemize}
\item For \(0\le i<p-1\) put \(T e_i=e_{i+1}\) if \(i+1\) is divisible by \(\delta\), and
\(A e_i=e_{i+1}\) otherwise.
\item Put \(A e_{p-1}=e_p\) and \(T e_{p-1}=T e_p=e_0\).
\end{itemize}

Here \(A\) is a union of nilpotent chains, \(T^2=0\), and the ranks are \(n-r,r\),
respectively. A combination \(a A+b T\) with \(ab\ne0\) is invertible. Its last column
supplies \(e_0\), so the extra \(e_0\) term of column \(p-1\) may be removed, leaving a
weighted cyclic permutation. Thus the stated rank conditions hold.

The word \(TA^\delta=e_0 e_{p-\delta}^*\) has rank one since only \(e_{p-\delta}\) starts
a chain of \(\delta\) shifts under \(A\). From \(e_0\) the successive forward steps reach
the whole basis, and there are returns to \(e_0\) of lengths \(p,n\) by choosing \(T\) at
\(p-1\), or \(A\) there followed by \(T\) at \(p\). On the row side starting from
\(e_{p-\delta}^*\), the unique incoming steps give all coordinate rows down to \(e_0^*\).
From \(e_0^*T=e_{p-1}^*+e_p^*\), successive right multiplications by \(A\), from zero
through \(\delta-1\) times, give the sums \(e_{p-1-j}^*+e_{p-j}^*\) for \(0\le j<\delta\).
Together with \(e_{p-\delta}^*\) these recover all remaining rows. Hence words of length
at most \(p\) yield a column basis and a row basis on the two sides. In the row
construction the largest length used is \((p-\delta)+1+(\delta-1)=p\). For any
\[
  k\ge p(p-1)+2p+\delta+1
\]
and any such two words of lengths \(i,j\), insert \(TA^\delta\) between them. The residual
\(k-i-j-\delta-1\ge p(p-1)\) can be filled by returns at its image \(e_0\), by \S\ref{sec:2.3}.
The resulting length-\(k\) products include every tensor of the two bases. This proves
normality, so the classification already gives \(i(S)\le N\).

Define
\[
  x=\sum_{j=0}^{\delta-1}(-1)^j e_{p-\delta+1+j}.
\]
We claim the nonzero functional
\[
  Z\longmapsto e_{p-1}^*Z e_0-e_{p-1-\delta}^*Z x
\]
vanishes on \(V_{N-1}\). In the second term the first \(\delta\) applications are forced
to be \(A^{\delta-1}T\) in chronological order. Indeed after \(0\le i<\delta-1\) shifts
the final two coordinates cancel under \(T\) and no earlier active \(T\)-column occurs in
the support. After \(\delta-1\) shifts the vector is \(e_p\), and \(T\) gives \(e_0\).
Starting at \(e_0\), a nonzero path to either target consists of some full returns
followed by the forward segment to that target. In both tests the length available for the
full returns is exactly
\[
  N-1-(p-1)=N-1-\delta-(p-1-\delta)=p^2 .
\]
In \(a p+b n=p^2\) with nonnegative integers \(a,b\), reduction modulo \(p\) gives \(p\mid
b\), and \(p n>p^2\) gives \(b=0\). Thus every return uses the short route. Writing
\(W=A^{\delta-1}T\) in chronological order, the unique contributing string for the first
test is \(W^{rp+r-1}A^{\delta-1}\). The second test has one extra initial \(W\) and one
fewer \(W\) on the final forward segment, giving the very same string. Both evaluations
there are 1. This proves the claimed vanishing and \(i(S)=N\). In particular the minimum
nonzero rank can even grow unboundedly in a family at distance one from the maximum.

\subsection{Minimum rank two in every size at least three}\label{sec:10.4}

For \(n=3\) take \(A=E_{02}+E_{10}\), \(B=E_{01}+E_{02}+E_{21}\), with \(E_{ij}=e_i
e_j^*\). The determinant of \(xA+yB\) is \(xy(x+y)\), and \(A,B,A-B\) each have rank two
by inspection of their columns. Put \(\ell=e_2^*-e_0^*\). Direct multiplication gives
\[
  \begin{gathered}
   \ell A=\ell B=-e_2^*,\\
   V_1e_2=\langle e_0\rangle,\qquad V_2e_2=\langle e_1\rangle,\\
   V_3e_2=\langle e_0+e_2\rangle,\qquad V_4e_2=\langle e_0,e_1\rangle .
  \end{gathered}
\]
Thus \(\ell V_5e_2=(\ell S)V_4e_2=0\). The functional \(Z\mapsto\ell Z e_2\) takes value
one on \(I\), so \(V_5\ne M\). At length six use the following products in ordinary matrix
order.
\[
  \begin{array}{ccc}
    AABAAB & AABABA & ABAABA\\
    ABABAA & ABABAB & BAABAA\\
    BAABAB & BABABA & BBABAA
  \end{array}
\]
Taking the words in row order, applying each from right to left, and
flattening in row-major order
\((0,0),(0,1),\ldots,(2,2)\) gives the nine rows
\[
  \begin{pmatrix}
  0&0&0&0&1&0&0&0&0\\
  0&0&0&1&0&0&0&0&0\\
  1&0&0&1&0&0&0&0&0\\
  0&0&1&0&0&1&0&0&0\\
  0&1&1&0&1&1&0&0&0\\
  0&0&1&0&0&0&0&0&1\\
  0&1&1&0&0&0&0&1&1\\
  1&0&0&0&0&0&1&0&0\\
  0&0&1&0&0&0&0&0&0
  \end{pmatrix}.
\]
In the determinant, rows \(1,2,9\) force columns \(5,4,3\) in one-based numbering. Rows
\(3,4,6\) then force columns \(1,6,9\), leaving only \(2,8,7\) for rows \(5,7,8\) in that
order. The unique contributing permutation \((5,4,1,6,2,9,8,7,3)\) in one-line notation
has \(15\) inversions. The determinant is \(-1\), proving \(i(S)=6\).

For \(n\ge4\) there is a useful family giving several consecutive indices. For \(2\le t\le
n-2\), set \(q=n-t\), and put
\[
  A=\sum_{j=0}^{t-1} E_{j+1,j},\qquad
  B=\sum_{j=t}^{n-2} E_{j+1,j}+E_{0,n-1}+E_{0,n-2}.
\]
The two ranks are \(t,q\), since the columns supported on each of the two consecutive
intervals are independent within that interval. Since the last column must use row zero,
the only determinant term for \(xA+yB\) comes from the full cycle, giving \((-1)^{n-1}x^t
y^q\). Thus the minimum nonzero rank is \(\min(t,q)\). We claim
\[
  i(S)=K-(t-1).
\]
In particular \(t=2\) proves the assertion at \(N\).

Decompose \(E\) as \(G=\langle e_t,\ldots,e_{n-1},e_0\rangle\) and the lines \(F_d=\mathbb
C e_d\) for \(1\le d<t\). Only \(G\) supports \(B\), with restriction \(C\), and \(A\)
advances the blocks cyclically in the order \(G,F_1,\ldots,F_{t-1}\), allowing zero
images. In particular \(A^t|_G=u v\), \(u=e_t,\ v=e_0^*|_G\). We have \(C^{q+1}=0\) and
\(v C^j u=1\) exactly at \(j=q-1,q\), zero for all other \(j\ge0\). Since \(vC^q u\ne0\),
the \(q+1\) columns \(C^i u\) and \(q+1\) rows \(v C^j\) for \(0\le i,j\le q\) form bases
of \(G,G^*\), by the nilpotent chains. A word containing \(B\) is supported on just one
block, since the counts of \(A\)'s before and after that occurrence determine both block
labels modulo \(t\). At the lengths considered next, both pure powers vanish.

Put \(H=\langle p,n\rangle\) for the numerical monoid and \(c=p(p-1)\) for its conductor
as proved in \S\ref{sec:2.3}. On \(G\) every excursion through the other blocks takes \(t\)
successive \(A\)'s. Successive excursions must be separated by \(q-1\) or \(q\) copies of
\(B\) for a nonzero product, costing \(p\) or \(n\) letters including one excursion. Thus
for \(k>n\) the \(G\)-to-\(G\) block is exactly the span of
\[
  C^i u\, v C^j,\qquad 0\le i,j\le q,\quad k-t-i-j\in H.
\]
Every such sum can be realized by inserting the indicated gaps. For \(k_*=c+t+2q=N+2-t\)
all these independent tensors occur. At \(k_*-1>n\) the sole missing tensor has \(i=j=q\),
since the residual length then equals \(c-1\).

At \(k=k_*\) we also obtain every other block. To send \(e_d\) to \(C^i u\), use \(t-d\)
steps of \(A\), any returns of total length \(k-(t-d)-i\) to \(u\), then \(i\) steps of
\(B\). For a row \(v C^j\) with output \(e_b\), \(1\le b<t\), use \(j\) steps of \(B\),
excursions preserving the row \(v\) of total length \(k-b-j\), and \(b\) steps of \(A\).
Indeed \(v C^h u v=v\) for \(h=q-1,q\). For \(e_d\mapsto e_b\), write \(k+d-b=(t+h)+g\)
with \(h=q-1\) or \(q\), \(g\in H\). Use \(A^{t-d}\), returns of length \(g\), then
\(B^h\) and \(A^b\) in order of application. All three residuals \(k-(t-d)-i,\ k-b-j,\ k+d-b\) are at least \(k-(n-1)\ge c>0\), since \(t-1+q=n-1\) and \(b-d\le t-2\). Hence
they lie in \(H\) and each constructed word contains a \(B\), isolating its block.
Fullness at \(k_*\) and failure at \(k_*-1\) prove the formula by persistence.

\section{A plateau in a normal pencil of nilpotents}\label{sec:plateau}

The proof of Proposition~\ref{prop:singular} used the dimensions of
specified restrictions. The unrestricted dimensions \(\dim V_j\)
can agree at consecutive lengths before fullness. We give a finite
calculation illustrating the distinction.

In size six let \(J=\sum_{i=0}^4 E_{i+1,i}\), \(T=e_0(e_4^*+e_5^*)\), and \(Q=TJ-JT\).
Since \(T^2=TJT=0\),
\[
  (I+tT)J(I-tT)=J+tQ .
\]
Thus every linear combination with a nonzero coefficient of \(J\) is similar to a multiple
of \(J\). Also \(Q^2=-TJ^2T=0\), since \(J^2e_0=e_2\). Their layer dimensions at
\(10,11,12\) are \(18,18,20\), and the first full length is \(22\).

For completeness the following calculation specifies the row reduction. For columns
\(c_i\) of a matrix \(X\) the two successor matrices are
\[
  XJ=(c_1,c_2,c_3,c_4,c_5,0),\qquad XQ=(0,0,0,c_0,c_0-c_1,-c_1).
\]
Start with the singleton \(I\) at length zero. At each step make a fresh empty pivot
table. For each of the two successors of each matrix from the previous table, apply the
following rule to its entries in positions \(6i+j\) for row \(i\), column \(j\). For a
nonzero candidate \(Z\), take the largest occupied position \(a\). If its slot is vacant,
store \(Z\) there and finish the candidate. Otherwise, with \(Y\) the matrix in that slot,
replace \(Z\) by \(Y_a Z-Z_a Y\) and repeat, discarding zero. The leading position
strictly decreases on replacement, which preserves the span with the stored matrices.
Distinct leading positions give independence. This computes a basis of \(V_{j+1}=V_j S\)
at every step.

Here are the pivot counts, with six digits giving the numbers in rows \(0,\ldots,5\) in
order. Their sums give the dimensions.
\[
  \begin{array}{cc|cc|cc|cc}
  j&\text{counts}&j&\text{counts}&j&\text{counts}&j&\text{counts}\\ \hline
  1&010001& 7&223211&13&543443&19&666555\\
  2&011001& 8&322321&14&554344&20&666655\\
  3&011101& 9&432232&15&555434&21&666665\\
  4&111111&10&443223&16&555543&22&666666\\
  5&221112&11&344322&17&655554&&\\
  6&232111&12&434432&18&665555&&
  \end{array}
\]
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{plain}
\bibliography{refs}
\end{document}